\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage[margin=2.5cm]{geometry}
\usepackage{xcolor,framed,needspace}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\usetikzlibrary{arrows.meta,fit,backgrounds,calc}
\usepackage{hyperref}
\definecolor{linkcolor}{HTML}{0F4F9E}
\definecolor{closedcolor}{HTML}{C8590B}
\hypersetup{
  colorlinks=true, linkcolor=linkcolor, citecolor=linkcolor, urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={Nonexistence of Closed-Form Densities for Stable Distributions beyond the Gaussian, Cauchy, and Lévy Cases}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{{\mathcal{C}_{\mathrm H}}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\St}{\mathcal{J}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\Ran}{\R_{\mathrm{an},\exp}}
\newcommand{\Rans}{\R_{\mathrm{an}^*,\exp}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\defeq}{\triangleq}
\DeclareMathOperator{\Ree}{Re}
\DeclareMathOperator{\Imm}{Im}
\DeclareMathOperator{\sgn}{sgn}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}

\title{Nonexistence of Closed-Form Densities for Stable Distributions\\ beyond the Gaussian, Cauchy, and L\'evy Cases}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{December 2026}

\providecommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\providecommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}
\providecommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}
\begin{document}

\maketitle

\begin{abstract}
Three stable distributions have a classical explicit density: the Gaussian, the Cauchy, and the L\'evy distributions. We ask whether another stable density, of index $\alpha\in\ocinterval02$ and skewness $\beta\in[-1,1]$, has a closed form, and we answer in two precise senses. First, a closed form is a finite expression in the exponential, the logarithm, and analytic functions restricted to compact sets, that is, a function definable in the structure $\Ran$. In this sense, only the three classical densities have a closed form. The distribution function and the quantile function have one only in the Cauchy case. Second, we consider differential equations. The density and the distribution function satisfy a linear differential equation with polynomial coefficients if and only if $\alpha$ is rational and either $\alpha\ne1$ or $\beta=0$. In all other cases, for example for the Landau distribution, the density, the distribution function, and the quantile function satisfy no algebraic differential equation, linear or not, on any open interval. For rational $\alpha$, our results do not exclude a formula that contains the sine function on an unbounded interval. The proofs compare two properties of an expansion at $0$ or at infinity: the growth of its coefficients, and the growth allowed by definability or by a differential equation. The same method applies to Laplace transforms. If a nonnegative random variable has finite moments of all orders, its Laplace transform has a closed form near the origin if and only if the variable has a finite exponential moment.
\end{abstract}



\section{Introduction}\label{sec:intro}

\subsection{Stable distributions}\label{subsec:stable}

A sum of independent Gaussian random variables is again Gaussian. The stable distributions are those that share this closure property under independent summation, up to changes of location and scale. Three of them have a classical explicit density: the Gaussian, the Cauchy, and the L\'evy distributions. This paper studies whether the other ones have a closed form. Table~\ref{tab:summary} summarizes the answers.

\begin{definition}\label{def:stable}
A random variable $X$ that is not almost surely constant is \emph{stable} if for every $n\ge2$ there exist $\sigma_n>0$ and $\mu_n\in\R$ such that, for independent copies $X_1,\dots,X_n$ of $X$,
\[
X_1+\dots+X_n\quad\text{has the same distribution as}\quad \sigma_nX+\mu_n .
\]
\end{definition}

Necessarily $\sigma_n=n^{1/\alpha}$ for a unique parameter $\alpha\in\ocinterval{0}{2}$, called the \emph{index} of stability. When $\alpha=2$, this recovers the classical $\sqrt n$ scaling of the Gaussian distributions; when $\alpha=1$, the sample mean $\frac1n(X_1+\dots+X_n)$ has the same distribution as $X$ up to translation. We refer to Nolan~\cite{Nolan2020} for the standard properties recalled in this subsection.

\emph{Role in limit theorems.} Stable distributions arise as the limits in distribution of normalized sums of independent, identically distributed random variables $X_1,X_2,\dots$. When $\EE[X_1^2]<\infty$, the classical central limit theorem yields a Gaussian limit for $(X_1+\dots+X_n-n\EE[X_1])/\sqrt n$. In the infinite-variance regime, the generalized central limit theorem shows that \emph{the nondegenerate limits in distribution of $(X_1+\dots+X_n-\mu_n)/\sigma_n$, for constants $\sigma_n>0$ and $\mu_n\in\R$, are the stable distributions.} For instance, if for some $\alpha\in\oointerval{0}{2}$ the tails satisfy
\begin{equation}\label{eq:tails}
x^\alpha\,\PP(X_1>x)\to c_+,\qquad x^\alpha\,\PP(X_1<-x)\to c_-\qquad(x\to\infty),\qquad c_++c_->0 ,
\end{equation}
then the limiting distribution is stable with index $\alpha$ and is determined, up to location and scale, by a single additional parameter, the \emph{skewness} $\beta\defeq(c_+-c_-)/(c_++c_-)\in[-1,1]$. The limit itself has power-law tails of the form~\eqref{eq:tails}. Thus $\alpha$ governs tail heaviness: for $\alpha<2$ the variance of a stable random variable is infinite, and for $\alpha\le1$ even $\EE[|X|]$ diverges.

\emph{Characteristic function.} For a random variable $X$, let $\varphi(t)\defeq\EE[e^{itX}]$, $t\in\R$, denote its characteristic function. For $0<\alpha\le2$ and $-1\le\beta\le1$, let $S_\alpha(\beta)$ be the distribution with characteristic function
\begin{equation}\label{eq:cf}
\varphi(t)=
\begin{cases}
\exp\big(-|t|^\alpha\,(1-i\beta\tan\frac{\pi\alpha}{2}\,\sgn t)\big), & \alpha\ne1,\\[3pt]
\exp\big(-|t|\,(1+i\beta\,\frac{2}{\pi}\,\sgn t\,\log|t|)\big), & \alpha=1.
\end{cases}
\end{equation}
Every stable distribution is the distribution of $\sigma X+\mu$ for some $X\sim S_\alpha(\beta)$, $\sigma>0$, and $\mu\in\R$. When $\alpha=2$, the skewness parameter $\beta$ drops out because $\tan\pi=0$.

\emph{Three explicit densities.} The three stable distributions with classical elementary densities all arise directly from Brownian motion. Let $(W_s)_{s\ge0}$ and $(W_s')_{s\ge0}$ be two independent standard Brownian motions, and set
\[
\Phi(x)\defeq\frac1{\sqrt{2\pi}}\int_{-\infty}^xe^{-u^2/2}\dd u,\qquad H\defeq\inf\{s\ge0:W_s=1\}.
\]
\begin{itemize}
\item $W_1$ is \emph{Gaussian} ($\alpha=2$), with density $\frac1{\sqrt{2\pi}}e^{-x^2/2}$.
\item $H$ has the \emph{L\'evy distribution} ($\alpha=\frac12$, $\beta=1$). By the reflection principle, $\PP(H\le x)=2\PP(W_x\ge1)=2(1-\Phi(x^{-1/2}))$ for $x>0$, giving the density $\frac1{\sqrt{2\pi}}x^{-3/2}e^{-1/(2x)}$ on $\oointerval{0}{\infty}$ and the Laplace transform $\EE[e^{-sH}]=e^{-\sqrt{2s}}$.
\item $W_H'$ has the \emph{Cauchy distribution} ($\alpha=1$, $\beta=0$): it is the ordinate at which planar Brownian motion $(W,W')$ first hits the vertical line $\{1\}\times\R$. Conditionally on $H$, it is centered Gaussian with variance $H$, so $\EE[e^{itW_H'}]=\EE[e^{-t^2H/2}]=e^{-|t|}$ and its density is $\frac1{\pi(1+x^2)}$.
\end{itemize}

\subsection{The closed-form problem}\label{subsec:question}

For all other pairs $(\alpha,\beta)$, stable densities are known through Fourier inversion integrals, series expansions, or higher special functions: Zolotarev~\cite{Zolotarev1994} represented them in terms of Meijer $G$-functions, and Penson and G\'orska~\cite{PensonGorska2010} expressed the one-sided densities ($\beta=1$) at rational indices $\alpha<1$ as finite sums of generalized hypergeometric functions. Whether an elementary formula might still exist for other parameter values has long remained open; Rocha, da Luz, Raposo, and Viswanathan~\cite[Conjecture~1]{RochaEtAl2019} conjectured that no symmetric stable density ($\beta=0$) with $\alpha\ne1,2$ admits an expression in elementary functions.

For the lognormal distribution, the situation is reversed: the density is elementary, yet no closed form is known for its Laplace transform or characteristic function. Leipnik~\cite{Leipnik1991} derived a series expansion for the characteristic function, while Asmussen, Jensen, and Rojas-Nandayapa~\cite{AsmussenEtAl2016} remarked on the absence of a closed-form Laplace transform and developed analytical approximations, without establishing an impossibility result within a formal class of functions.

The two questions are of the same nature. In both settings, the Fourier or Laplace transform of an explicit function need not have a closed form. Theorem~\ref{thm:A} treats this question for the stable densities, and Theorem~\ref{thm:B} for the Laplace transforms of random variables with finite moments, near the origin.

Proving that no closed form exists does not mean that these functions are inaccessible or difficult to evaluate numerically; all of them can be computed to arbitrary precision. Rather, it asserts that no exact expression can be constructed in finitely many steps from the permitted primitives.

\subsection{Definition of closed forms}\label{subsec:closed}

Making nonexistence precise requires specifying the permitted primitives. We allow arithmetic operations, $\exp$, $\log$, and the restriction to a compact cube of every function that is real-analytic in a neighborhood of that cube.

\begin{definition}\label{def:restricted}
A \emph{restricted analytic function} is the restriction to a cube $[-1,1]^n$, $n\ge1$, of a real-valued function that is represented by a convergent power series near every point of $[-1,1]^n$.
\end{definition}

\begin{definition}[Closed form]\label{def:closed}
Let $I\subset\R$ be an interval, bounded or not. A function $F:I\to\R$ \emph{has a closed form} if $I$ can be partitioned into finitely many intervals and points on each of which $F(x)$ is given by a single expression built in finitely many steps from $x$ and real constants using
\begin{itemize}
\item sums, products, and quotients;
\item the functions $\exp$ and $\log$;
\item restricted analytic functions, evaluated at expressions taking values in $[-1,1]$.
\end{itemize}
We denote by $\cD\defeq\{F:F\text{ has a closed form}\}$ the class of all such functions.
\end{definition}

The class $\cD$ contains the following functions.
\begin{itemize}
\item Real powers $x^a=\exp(a\log x)$ on $\oointerval{0}{\infty}$, for every $a\in\R$.
\item The restriction to any compact interval of any function analytic in a neighborhood of that interval, since rescaling turns it into a restricted analytic function. This includes $\sin x$ on $[0,10^6]$ as well as Bessel and hypergeometric functions on compact intervals where they are analytic.
\item The function $\arctan$ on all of $\R$: on $[-1,1]$ it is a restricted analytic function, for $x>1$ it equals $\frac\pi2-\arctan(1/x)$ with $1/x\in[-1,1]$, and the case $x<-1$ is analogous.
\end{itemize}
In particular, the three explicit densities of Section~\ref{subsec:stable} belong to $\cD$. The next theorem identifies $\cD$ with a class of definable functions. A function is definable in a structure if a finite formula with quantifiers, built from the functions of the structure, describes its graph. A structure is \emph{o-minimal} if every subset of $\R$ definable in it is a finite union of points and intervals. For instance, the zero set of $\sin$ on $\R$ is $\pi\Z$, which is not such a union, so $\sin$ on $\R$ is not definable in any o-minimal structure. Section~\ref{subsec:omin} gives the precise definitions.

\begin{theorem}[van den Dries, Macintyre, and Marker {\cite[Corollaries~4.7 and~5.13]{DMM1994}}]\label{thm:DMM94}
The class $\cD$ coincides with the class of functions of one variable, on an interval, that are definable in the structure $\Ran$ generated by $\exp$ and all restricted analytic functions. Moreover, $\Ran$ is o-minimal.
\end{theorem}

Theorem~\ref{thm:DMM94} has two consequences. First, $\cD$ is closed under many operations that do not appear explicitly in Definition~\ref{def:closed}: composition, inversion of monotone functions, differentiation, and implicit definition via equations with coefficients in $\cD$. For instance, the Lambert $W$ function, which is the inverse of $x\mapsto xe^x$ on $\cointerval{-1}{\infty}$, belongs to $\cD$. Second, functions in $\cD$ cannot oscillate infinitely often: for every $F\in\cD$, the zero set $\{x:F(x)=0\}$ is a finite union of points and intervals.

\emph{Choice of the class $\cD$.} A satisfactory formalization of closed forms should be large enough to include every expression normally regarded as explicit, yet structured enough to admit rigorous impossibility proofs. Theorem~\ref{thm:DMM94} supplies both properties simultaneously, explaining why certain operations are included while others must be excluded.
\begin{enumerate}
\item \emph{Trigonometric functions on unbounded intervals are excluded.} If $\sin$ is adjoined on an unbounded interval, its zero set produces $\Z$, and from $\Z$ together with addition and multiplication one can define every Borel subset of every $\R^m$ (Section~\ref{subsec:omin}). Every Borel function would then become definable regardless of whether it admits an explicit expression; o-minimality breaks down, the equivalence in Theorem~\ref{thm:DMM94} fails, and our method no longer applies. Accordingly, the definability theorems below do not address expressions involving $\sin$ on unbounded intervals.
\item \emph{Integration is excluded,} since the stable density is itself defined by the Fourier inversion integral. If one instead enlarges the class to solutions of linear differential equations, the classification changes completely: Theorem~\ref{thm:dfinite} determines the exact boundary for linear equations with polynomial coefficients.
\item \emph{All restricted analytic functions, together with $\exp$ and $\log$, are included.} Because a function analytic near a compact box is locally represented by convergent power series, $\cD$ already encompasses many functions not ordinarily considered closed forms. An impossibility result for $\cD$ is therefore strictly stronger than one restricted to expressions built from $\exp$, $\log$, and algebraic functions.
\end{enumerate}
Section~\ref{sec:larger} shows that $\cD$ can be enlarged to convergent generalized power series without affecting any of our results, and gives a larger class for which the method fails.

\subsection{Results}\label{subsec:results}

\begin{mainresult}
\begin{theorem}[Stable densities]\label{thm:A}
The density of a stable distribution has a closed form, in the sense of Definition~\ref{def:closed}, if and only if the distribution is Gaussian \textup{(}$\alpha=2$\textup{)}, Cauchy \textup{(}$\alpha=1$, $\beta=0$\textup{)}, or L\'evy \textup{(}$\alpha=\frac12$, $\beta=\pm1$\textup{)}.
\end{theorem}
\end{mainresult}

\paragraph{Scope of Theorem~\ref{thm:A}.}
The obstruction in Theorem~\ref{thm:A} is global: restricted to any compact interval inside its domain of analyticity, every stable density belongs to $\cD$ by Definition~\ref{def:closed}. In the L\'evy case, $\beta=-1$ denotes the distribution of $-X$ for a L\'evy variable $X$. Figure~\ref{fig:domain} locates the three definable families in the $(\alpha,\beta)$-plane. Rocha et al.~\cite{RochaEtAl2019} raised the analogous question in the symmetric case for elementary functions, and Raposo et al.~\cite{RaposoEtAl2026} recently gave a Mellin-transform treatment for general skewness in the elementary setting; here the permitted primitives include arbitrary restricted analytic functions, while $\sin$ is allowed only on bounded intervals. For an irrational index $\alpha$, Theorem~\ref{thm:ade} below also excludes every formula that contains $\sin$ on an unbounded interval. For a rational index, such formulas are not excluded by our results. The conjecture of Rocha et al.\ is therefore proved here for irrational $\alpha$, and for rational $\alpha$ only under the restriction on $\sin$. For $1<\alpha<2$ and $-1<\beta\le1$, the proof of Proposition~\ref{prop:twosided} also shows that $f$ has no closed form on any half-line $\oointerval{x_0}\infty$.

\newcommand{\curveAo}{(-5.000,0.0123)(-3.215,0.0218)(-2.590,0.0286)(-2.081,0.0373)(-1.676,0.0483)(-1.337,0.0626)(-1.069,0.0802)(-0.853,0.1018)(-0.672,0.1293)(-0.525,0.1635)(-0.406,0.2046)(-0.305,0.2565)(-0.164,0.3817)(0.000,0.6366)(0.164,0.3817)(0.305,0.2565)(0.406,0.2046)(0.525,0.1635)(0.672,0.1293)(0.853,0.1018)(1.069,0.0802)(1.337,0.0626)(1.676,0.0483)(2.081,0.0373)(2.590,0.0286)(3.215,0.0218)(5.000,0.0123)}
\newcommand{\curveAs}{(-5.000,0.0000)(-0.955,0.0006)(-0.916,0.0423)(-0.787,0.3879)(-0.734,0.4436)(-0.703,0.4577)(-0.664,0.4625)(-0.623,0.4576)(-0.567,0.4414)(-0.193,0.2962)(0.063,0.2275)(0.231,0.1946)(0.423,0.1654)(0.641,0.1399)(0.889,0.1179)(1.183,0.0984)(1.514,0.0820)(1.901,0.0679)(2.352,0.0560)(2.875,0.0460)(3.476,0.0377)(5.000,0.0250)}
\newcommand{\curveBo}{(-5.000,0.0133)(-3.628,0.0220)(-2.651,0.0352)(-2.266,0.0442)(-1.943,0.0547)(-1.663,0.0675)(-1.422,0.0824)(-1.218,0.0996)(-1.046,0.1185)(-0.884,0.1417)(-0.741,0.1681)(-0.490,0.2327)(-0.135,0.3578)(-0.064,0.3738)(0.000,0.3790)(0.064,0.3738)(0.135,0.3578)(0.490,0.2327)(0.741,0.1681)(0.884,0.1417)(1.046,0.1185)(1.218,0.0996)(1.422,0.0824)(1.663,0.0675)(1.943,0.0547)(2.266,0.0442)(2.651,0.0352)(3.628,0.0220)(5.000,0.0133)}
\newcommand{\curveBs}{(-5.000,0.0000)(-1.690,0.0000)(-1.594,0.0007)(-1.533,0.0032)(-1.428,0.0190)(-1.339,0.0492)(-1.051,0.2060)(-0.907,0.2665)(-0.756,0.3016)(-0.685,0.3093)(-0.598,0.3127)(-0.478,0.3090)(-0.323,0.2951)(0.338,0.2074)(0.750,0.1620)(1.171,0.1274)(1.618,0.1005)(2.232,0.0749)(2.989,0.0545)(3.886,0.0394)(5.000,0.0280)}
\newcommand{\curveCo}{(-5.000,0.0122)(-3.849,0.0201)(-2.991,0.0320)(-2.651,0.0397)(-2.338,0.0492)(-2.067,0.0604)(-1.834,0.0729)(-1.472,0.1005)(-1.160,0.1357)(-0.853,0.1843)(-0.290,0.2935)(-0.141,0.3121)(-0.069,0.3168)(0.000,0.3183)(0.069,0.3168)(0.141,0.3121)(0.290,0.2935)(0.853,0.1843)(1.160,0.1357)(1.472,0.1005)(1.834,0.0729)(2.067,0.0604)(2.338,0.0492)(2.651,0.0397)(2.991,0.0320)(3.849,0.0201)(5.000,0.0122)}
\newcommand{\curveCs}{(-5.000,0.0000)(-2.324,0.0002)(-2.109,0.0026)(-1.957,0.0090)(-1.781,0.0266)(-1.611,0.0574)(-1.091,0.1996)(-0.884,0.2453)(-0.771,0.2628)(-0.663,0.2744)(-0.552,0.2813)(-0.439,0.2838)(-0.269,0.2802)(-0.078,0.2686)(0.164,0.2470)(0.811,0.1810)(1.160,0.1499)(1.611,0.1173)(2.081,0.0916)(2.651,0.0690)(3.313,0.0510)(4.075,0.0373)(5.000,0.0266)}
\newcommand{\curveDo}{(-5.000,0.0100)(-3.988,0.0169)(-3.231,0.0273)(-2.635,0.0428)(-2.152,0.0645)(-1.768,0.0918)(-1.422,0.1272)(-1.125,0.1666)(-0.588,0.2486)(-0.382,0.2747)(-0.182,0.2913)(0.000,0.2965)(0.182,0.2913)(0.382,0.2747)(0.588,0.2486)(1.125,0.1666)(1.422,0.1272)(1.768,0.0918)(2.152,0.0645)(2.635,0.0428)(3.231,0.0273)(3.988,0.0169)(5.000,0.0100)}
\newcommand{\curveDs}{(-5.000,0.0000)(-2.819,0.0009)(-2.500,0.0053)(-2.252,0.0156)(-2.012,0.0356)(-1.781,0.0664)(-1.573,0.1032)(-1.080,0.2016)(-0.822,0.2430)(-0.692,0.2582)(-0.561,0.2692)(-0.431,0.2757)(-0.290,0.2782)(-0.069,0.2737)(0.176,0.2594)(0.422,0.2387)(1.091,0.1735)(1.472,0.1401)(1.902,0.1089)(2.353,0.0837)(2.881,0.0621)(3.478,0.0451)(4.180,0.0319)(5.000,0.0222)}
\newcommand{\curveEo}{(-5.000,0.0071)(-4.075,0.0129)(-3.395,0.0221)(-2.866,0.0358)(-2.411,0.0559)(-2.039,0.0813)(-1.689,0.1145)(-1.373,0.1520)(-0.771,0.2322)(-0.507,0.2616)(-0.248,0.2809)(-0.124,0.2857)(0.000,0.2874)(0.124,0.2857)(0.248,0.2809)(0.507,0.2616)(0.771,0.2322)(1.373,0.1520)(1.689,0.1145)(2.039,0.0813)(2.411,0.0559)(2.866,0.0358)(3.395,0.0221)(4.075,0.0129)(5.000,0.0071)}
\newcommand{\curveEs}{(-5.000,0.0000)(-3.696,0.0003)(-3.183,0.0024)(-2.788,0.0093)(-2.471,0.0226)(-2.180,0.0442)(-1.888,0.0768)(-1.624,0.1149)(-1.046,0.2077)(-0.761,0.2453)(-0.606,0.2605)(-0.464,0.2706)(-0.320,0.2768)(-0.170,0.2791)(-0.044,0.2779)(0.088,0.2738)(0.374,0.2568)(0.653,0.2325)(1.337,0.1633)(1.702,0.1297)(2.109,0.0986)(2.530,0.0737)(3.023,0.0526)(3.578,0.0364)(4.216,0.0246)(5.000,0.0159)}
\newcommand{\curveFo}{(-5.000,0.0039)(-4.145,0.0084)(-3.544,0.0160)(-3.055,0.0285)(-2.620,0.0478)(-2.252,0.0727)(-1.902,0.1045)(-1.585,0.1399)(-0.916,0.2225)(-0.616,0.2539)(-0.456,0.2668)(-0.298,0.2762)(-0.146,0.2817)(0.000,0.2835)(0.146,0.2817)(0.298,0.2762)(0.456,0.2668)(0.616,0.2539)(0.916,0.2225)(1.585,0.1399)(1.902,0.1045)(2.252,0.0727)(2.620,0.0478)(3.055,0.0285)(3.544,0.0160)(4.145,0.0084)(5.000,0.0039)}
\newcommand{\curveFs}{(-5.000,0.0000)(-4.022,0.0010)(-3.461,0.0051)(-3.007,0.0147)(-2.635,0.0309)(-2.309,0.0538)(-1.970,0.0874)(-1.676,0.1239)(-1.024,0.2130)(-0.711,0.2487)(-0.552,0.2626)(-0.390,0.2729)(-0.234,0.2791)(-0.073,0.2813)(0.073,0.2797)(0.221,0.2749)(0.543,0.2546)(0.853,0.2258)(1.547,0.1501)(1.888,0.1163)(2.280,0.0841)(2.666,0.0599)(3.119,0.0397)(3.628,0.0252)(4.234,0.0151)(5.000,0.0085)}
\newcommand{\curveGo}{(-5.000,0.0005)(-4.216,0.0033)(-3.662,0.0099)(-3.199,0.0218)(-2.788,0.0404)(-2.426,0.0648)(-2.067,0.0969)(-1.741,0.1322)(-1.035,0.2158)(-0.692,0.2503)(-0.507,0.2645)(-0.335,0.2743)(-0.164,0.2802)(0.000,0.2821)(0.164,0.2802)(0.335,0.2743)(0.507,0.2645)(0.692,0.2503)(1.035,0.2158)(1.741,0.1322)(2.067,0.0969)(2.426,0.0648)(2.788,0.0404)(3.199,0.0218)(3.662,0.0099)(4.216,0.0033)(5.000,0.0005)}
\newcommand{\densitycurve}[5]{
  \begin{scope}[shift={(1.74*#2,1.72*#1)}]
  \edef\fillcurve{\noexpand\fill[#4 fill,x=#5*0.153cm,y=2.05cm] plot coordinates {\csname curve#3\endcsname}--(5,0)--(-5,0)--cycle;}%
  \edef\drawcurve{\noexpand\draw[#4 line,line join=round,x=#5*0.153cm,y=2.05cm] plot coordinates {\csname curve#3\endcsname};}%
  \fillcurve
  \draw[black!40,line width=.4pt] (-0.765,0)--(0.765,0);
  \drawcurve
  \end{scope}}
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize,
 other fill/.style={fill=black!12}, other line/.style={draw=black!60,line width=.6pt},
 closed fill/.style={fill=closedcolor!35}, closed line/.style={draw=closedcolor,line width=1.2pt},
 cell/.style={fill=closedcolor!9,draw=closedcolor!60,line width=.5pt,rounded corners=2pt},
 ax/.style={-{Stealth[length=5pt]},line width=.5pt}]
\foreach \c/\r in {0/1,0/-1,2/0} \draw[cell] (1.74*\c-0.83,1.72*\r-0.12) rectangle (1.74*\c+0.83,1.72*\r+1.43);
\draw[cell] (1.74*6-0.83,-1.72-0.12) rectangle (1.74*6+0.83,1.72+1.43);
\foreach \c/\n in {1/B,2/C,3/D,4/E,5/F} {
  \densitycurve{1}{\c}{\n s}{other}{1}
  \densitycurve{-1}{\c}{\n s}{other}{-1}}
\foreach \c/\n in {0/A,1/B,3/D,4/E,5/F} {\densitycurve{0}{\c}{\n o}{other}{1}}
\densitycurve{1}{0}{As}{closed}{1}
\densitycurve{-1}{0}{As}{closed}{-1}
\densitycurve{0}{2}{Co}{closed}{1}
\densitycurve{0}{6}{Go}{closed}{1}
\node[anchor=north east,inner sep=2pt] at (0.83,1.72+1.43) {\textbf{L\'evy}};
\node[anchor=north west,inner sep=2pt] at (-0.83,-1.72+1.43) {\textbf{L\'evy}};
\node[anchor=north,inner sep=2pt] at (1.74*2,1.43) {\textbf{Cauchy}};
\node[anchor=north,inner sep=2pt] at (1.74*6,1.43) {\textbf{Gaussian}};
\node[anchor=north,inner sep=2pt,align=center] at (1.74*6,-0.35) {the same\\ for all $\beta$};
\draw[ax] (-1.25,-1.95)--(-1.25,3.35) node[above] {$\beta$};
\foreach \r/\l/\t in {1/{$1$}/{skewed to\\ the right},0/{$0$}/{symmetric},-1/{$-1$}/{skewed to\\ the left}}
  {\draw (-1.32,1.72*\r+0.5)--(-1.18,1.72*\r+0.5);
   \node[left,align=right] at (-1.32,1.72*\r+0.5) {\t~~\l};}
\draw[ax] (-1.0,-2.3)--(11.5,-2.3) node[right] {$\alpha$};
\foreach \c/\l in {0/{\frac12},1/{\frac34},2/1,3/{\frac54},4/{\frac32},5/{\frac74},6/2}
  \draw (1.74*\c,-2.23)--(1.74*\c,-2.37) node[below] {$\l$};
\draw[ax] (2.9,-3.2)--(-0.9,-3.2) node[midway,below] {slower decay at infinity};
\draw[ax] (7.5,-3.2)--(11.25,-3.2) node[midway,below] {faster decay at infinity};
\begin{scope}[yshift=3.72cm]
\path[closed fill,closed line] (1.6,-0.1) rectangle (2.1,0.14); \node[right] at (2.15,0.02) {density with a closed form};
\path[other fill,other line] (6.9,-0.1) rectangle (7.4,0.14); \node[right] at (7.45,0.02) {density without a closed form};
\end{scope}
\end{tikzpicture}
\caption{Shapes of the stable densities across the $(\alpha,\beta)$-plane. Each small curve is the density of $S_\alpha(\beta)$, up to translation, on the window $[-5,5]$, with the same scales for all curves. Indices smaller than $\frac12$ are not shown. For $\alpha<1$ and $\beta=\pm1$, the support is a half-line. By Theorem~\ref{thm:A}, only the framed densities have a closed form in $\cD$. At $\alpha=\frac74$, the density is close to a Gaussian curve, but it has no closed form. The index-one regime is treated in Section~\ref{sec:one}, the one-sided regime ($\alpha<1$, $\beta=\pm1$) in Section~\ref{sec:onesided}, and all remaining cases in Section~\ref{sec:twosided}.}
\label{fig:domain}
\end{figure}

The distribution function of $X$ is $G(x)\defeq\PP(X\le x)$, and the quantile function is its inverse $G^{-1}$ on $\oointerval{0}{1}$.

\begin{mainresult}
\begin{corollary}[Distribution functions and quantiles]\label{cor:cdf}
The distribution function of a stable distribution has a closed form if and only if the distribution is Cauchy. The same holds for the quantile function.
\end{corollary}
\end{mainresult}

We next let $f$ be a stable density on $\R$ and ask when it satisfies a linear differential equation
\[
\sum_{j=0}^d p_j(x) f^{(j)}(x)=0\qquad (x\in\R),\qquad
p_0,\dots,p_d\in\R[x],\quad p_d\ne0 .
\]
A smooth function satisfying such an equation is called \emph{D-finite}.

\begin{mainresult}
\begin{theorem}[Linear differential equations for stable distributions]\label{thm:dfinite}
The density of a stable distribution is D-finite on $\R$ if and only if
\[
\alpha\in\Q
\qquad\text{and}\qquad
(\alpha\ne1\ \text{or}\ \beta=0).
\]
The same criterion holds for its distribution function.
\end{theorem}
\end{mainresult}

Theorem~\ref{thm:dfinite} concerns linear equations. Most functions used in practice satisfy a differential equation that need not be linear. We say that an analytic function $u$ on an open interval $J$ \emph{satisfies an algebraic differential equation} on $J$ if there are an integer $m\ge0$ and a nonzero real polynomial $A$ in $m+2$ variables such that
\[
A\big(x,u(x),u'(x),\dots,u^{(m)}(x)\big)=0\qquad(x\in J).
\]
For instance, $u=\exp\exp x$ is not D-finite, but it satisfies $u\,u''-u'^2-u\,u'=0$. The functions with this property are stable under algebraic operations, composition, local inversion, differentiation, and integration (Lemma~\ref{lem:closure-da}). They include all the functions obtained in this way from $\exp$, $\log$, the trigonometric functions, the error function, the Bessel functions and the generalized hypergeometric functions, without the restriction on unbounded oscillations that $\cD$ imposes.

\begin{mainresult}
\begin{theorem}[Algebraic differential equations for stable distributions]\label{thm:ade}
Let $f$, $G$ and $G^{-1}$ be the density, the distribution function and the quantile function of a stable distribution of index $\alpha$ and skewness $\beta$. The following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] $\alpha\in\Q$ and $(\alpha\ne1$ or $\beta=0)$;
\item[\textup{(ii)}] $f$ satisfies an algebraic differential equation on some nonempty open interval on which $f>0$;
\item[\textup{(iii)}] $G$ satisfies an algebraic differential equation on some nonempty open interval on which $f>0$;
\item[\textup{(iv)}] $G^{-1}$ satisfies an algebraic differential equation on some nonempty open interval.
\end{enumerate}
\end{theorem}
\end{mainresult}

Consequently, for an irrational index, and for the skew distributions of index one, among which the Landau distribution ($\alpha=1$, $\beta=1$) of the energy loss of fast particles~\cite{Landau1944}, no formula built from the functions listed above and finitely many antiderivatives represents the density, the distribution function or the quantile function, even on a small interval. Passing from linear to nonlinear equations creates no new case. Table~\ref{tab:summary} summarizes the classification.

\begin{table}[!htb]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccc@{}}
\toprule
Stable distribution & closed form & linear equation & algebraic equation\\
\midrule
Cauchy ($\alpha=1$, $\beta=0$) & $f$, $G$, $G^{-1}$ & $f$, $G$ & $f$, $G$, $G^{-1}$\\
Gaussian ($\alpha=2$), L\'evy ($\alpha=\frac12$, $\beta=\pm1$) & $f$ & $f$, $G$ & $f$, $G$, $G^{-1}$\\
other cases with $\alpha\in\Q$, $\alpha\ne1$ & none & $f$, $G$ & $f$, $G$, $G^{-1}$\\
$\alpha=1$, $\beta\ne0$ & none & none & none\\
$\alpha\notin\Q$ & none & none & none\\
\bottomrule
\end{tabular}
\caption{Functions among the density $f$, the distribution function $G$, and the quantile function $G^{-1}$ that have a closed form in the sense of Definition~\ref{def:closed}, satisfy a linear differential equation with polynomial coefficients on $\R$, or satisfy an algebraic differential equation. The column of linear equations does not consider $G^{-1}$. In the Cauchy case, $G^{-1}(p)=-\cot(\pi p)$ satisfies no such equation, because it has infinitely many poles.}\label{tab:summary}
\end{table}

The necessity part of Theorem~\ref{thm:dfinite} is local. It already holds on any nonempty open interval on which the density is positive (whereas for a one-sided distribution, $f$ vanishes identically on the complementary half-line). At rational indices, the global differential equation may have a singular point at $0$.

For $\alpha\ne1$, the sufficiency part for the density is essentially known. Uchaikin and Zolotarev~\cite[Theorem~6.3.3]{UchaikinZolotarev1999} show that, for every rational index $\alpha=m/n\ne1$, the density on $\oointerval0\infty$ is the real part of a solution of an explicit linear differential equation of order $\max(m-1,n-1)$. Hatzinikitas and Pachos~\cite{HatzinikitasPachos2008} give finite sums of generalized hypergeometric functions for rational indices. We include a short proof by Fourier transformation that treats all cases at once. The necessity part, the case $\alpha=1$, and Theorem~\ref{thm:ade} are new to our knowledge.

Our final main theorem concerns integral transforms. We say that $X$ has a \emph{finite exponential moment} if $\EE[e^{r|X|}]<\infty$ for some $r>0$.

\needspace{12\baselineskip}
\begin{mainresult}
\begin{theorem}[Laplace transforms and characteristic functions]\label{thm:B}
Let $X$ be a random variable whose moments $\EE[|X|^n]$, $n\ge1$, are all finite.
\begin{enumerate}
\item[\textup{(i)}] If $X\ge0$, the Laplace transform $s\mapsto\EE[e^{-sX}]$ has a closed form on some interval $\oointerval{0}{\varepsilon}$, $\varepsilon>0$, if and only if $X$ has a finite exponential moment.
\item[\textup{(ii)}] The real part $t\mapsto\EE[\cos(tX)]$ of the characteristic function has a closed form on some interval $\oointerval{0}{\varepsilon}$, $\varepsilon>0$, if and only if $X$ has a finite exponential moment.
\end{enumerate}
\end{theorem}
\end{mainresult}

The moments of $X$ are, up to sign, the Taylor coefficients of the Laplace transform at the origin. Whenever they grow too rapidly, the formal Taylor series at $0$ diverges for every $s\neq0$, which Lemma~\ref{lem:DMM} rules out for functions in $\cD$. The hypothesis that all moments are finite cannot be dropped: the L\'evy distribution has no finite moment of order $n\ge1$, yet its Laplace transform $s\mapsto e^{-\sqrt{2s}}$ belongs to $\cD$.

\begin{corollary}\label{cor:LN}
Let $X$ be nondegenerate lognormal, or have a Weibull distribution with shape parameter less than $1$. Let $Y\ge0$ be a random variable on the same probability space whose moments are all finite. Then the Laplace transform of $X+Y$ and the real part of its characteristic function have no closed form on any interval $\oointerval{0}{\varepsilon}$.
\end{corollary}

In particular, the Laplace transform of any finite sum of lognormal random variables, independent or not, admits no closed form near $0$.

Only the real part of the characteristic function appears in~\textup{(ii)}, because the imaginary part vanishes for a symmetric random variable, whatever its moments. The method of Theorem~\ref{thm:ade} applies to Laplace transforms as well. Here the finite exponential moment is replaced by an arithmetic condition on the growth of the moments.

\begin{corollary}[Laplace transforms and algebraic differential equations]\label{cor:weibull}
Let $X\ge0$ be a random variable whose moments are all finite, and let $\mathcal L(s)\defeq\EE[e^{-sX}]$ for $s>0$.
\begin{enumerate}
\item[\textup{(i)}] Suppose that $\mathcal L$ satisfies an algebraic differential equation on some nonempty open interval of $\oointerval{0}{\infty}$. Then there are constants $C$ and $\sigma$ with $\EE[X^n]\le C^{n+1}(n!)^{\sigma+1}$ for all $n\ge0$, and the smallest such $\sigma\ge0$ is a rational number.
\item[\textup{(ii)}] If $X$ is nondegenerate lognormal, then $\mathcal L$ satisfies no algebraic differential equation on any nonempty open interval.
\item[\textup{(iii)}] If $X$ has a Weibull distribution with shape parameter $\tau\in\oointerval{0}{1}$, then $\mathcal L$ satisfies an algebraic differential equation on some nonempty open interval if and only if $\tau$ is rational. In this case, $\mathcal L$ is D-finite on $\oointerval{0}{\infty}$.
\end{enumerate}
\end{corollary}

\subsection{Context and relation to previous work}\label{subsec:new}

The study of explicit formulas for stable densities begins with the classical series expansions of Bergstr\"om~\cite{Bergstrom1952} and the comprehensive monograph of Zolotarev~\cite{Zolotarev1986}. Beyond elementary expressions, Zolotarev~\cite{Zolotarev1994} represented stable densities through Meijer $G$-functions, while Penson and G\'orska~\cite{PensonGorska2010} expressed the one-sided densities ($\beta=1$) at rational indices $\alpha<1$ as finite sums of generalized hypergeometric functions. On the negative side, Rocha, da Luz, Raposo, and Viswanathan~\cite{RochaEtAl2019} conjectured that no symmetric stable density ($\beta=0$) other than the Cauchy and Gaussian distributions admits an elementary closed form, and Raposo, da Luz, and Viswanathan~\cite{RaposoEtAl2026} recently investigated the same question for general skewness via Mellin transforms in the elementary setting. Theorem~\ref{thm:A} answers the question for all $(\alpha,\beta)$ within the class $\cD$. Theorem~\ref{thm:dfinite} complements the special-function representations of~\cite{Zolotarev1994,PensonGorska2010,HatzinikitasPachos2008} and the differential equations of~\cite{UchaikinZolotarev1999}: the density is D-finite on $\R$ if and only if the index is rational and the distribution is not a skew distribution of index one. Theorem~\ref{thm:ade} shows that nonlinear algebraic differential equations do not help in the remaining cases. We found no earlier statement of this kind for stable distributions.

Our definability obstructions build on a theorem of van den Dries, Macintyre, and Marker~\cite[Corollary~5.5]{DMM1997} (recalled below as Lemma~\ref{lem:DMM}; see also Soufflet~\cite[Theorem~2.5]{Soufflet2002} for broader log-exponential expansions), which forces every asymptotic power series of a function in $\cD$ to converge. Combined with the Bergstr\"om--Zolotarev expansions~\cite{Bergstrom1952,Zolotarev1986}, this criterion quickly excludes all two-sided distributions with $1<\alpha<2$ or with $\alpha<1$ and $|\beta|<1$ (Section~\ref{sec:twosided}), and likewise yields the nondefinability of the Gaussian distribution function $\Phi$, already established by van den Dries, Macintyre, and Marker~\cite[Theorem~5.11]{DMM1997}, from which Corollary~\ref{cor:cdf} follows for all remaining distribution and quantile functions. By contrast, two boundary regimes require dedicated analytic arguments. For one-sided distributions ($\alpha<1$, $|\beta|=1$, $\alpha\ne\frac12$), all power-series coefficients at $0^+$ vanish; we combine the integral representation of Ibragimov and Chernin~\cite{IbragimovChernin1959}, Zolotarev~\cite{Zolotarev1964}, and Kanter~\cite{Kanter1975} with a Borel-transform analysis of Stirling's series to isolate $\alpha=\frac12$ (Section~\ref{sec:onesided}). For skew distributions of index $\alpha=1$ ($\beta\ne0$), the logarithmic phase in~\eqref{eq:cf} introduces logarithmic terms into the tail expansion, which we remove by a logarithmic shift before deriving a global formal identity via Hankel's contour integral (Section~\ref{sec:one}).

Theorem~\ref{thm:ade} rests on the theory of formal solutions of differential equations. Maillet~\cite{Maillet1903} proved that the coefficients of a formal power series solution of an algebraic differential equation grow at most like a power of $n!$. Malgrange~\cite{Malgrange1989} and Sibuya~\cite[Appendix~2]{Sibuya1990} identified the possible powers, which are rational numbers. The coefficients of the expansions of the stable densities grow like $(n!)^{\alpha-1}$ or $(n!)^{1/\alpha-1}$ up to geometric factors, so they contradict this rationality when $\alpha$ is irrational. In the one-sided case, where all the coefficients at $0^+$ vanish, we first combine finitely many analytic continuations of the density (Section~\ref{subsec:proof-ade}). For the Gamma function, the corresponding statement is H\"older's theorem~\cite{Holder1887}; see the survey of Rubel~\cite{Rubel1989}.

A parallel literature addresses the Laplace transform and characteristic function of heavy-tailed distributions with finite moments of all orders, in particular the lognormal distribution, for which Leipnik~\cite{Leipnik1991} obtained a series expansion of the characteristic function and Asmussen, Jensen, and Rojas-Nandayapa~\cite{AsmussenEtAl2016} developed analytical approximations in the absence of a closed-form Laplace transform. Applying Lemma~\ref{lem:DMM} to the moment expansion at the origin yields a concise characterization in Theorem~\ref{thm:B} and Corollary~\ref{cor:LN}: within $\cD$, definability near zero is equivalent to the existence of a finite exponential moment.

\subsection{Method and plan of the paper}\label{subsec:method}

All the proofs use an expansion of the function at $0$ or at infinity, and the growth of its coefficients. The coefficients of the stable densities grow like a power of $n!$. By Lemma~\ref{lem:DMM}, the asymptotic power series of a function in $\cD$ converges. By Theorem~\ref{thm:gevrey}, the series of a solution of an algebraic differential equation can diverge, but then its growth order is rational. The proofs of nondefinability take one of two forms.
\begin{enumerate}
\item \emph{Direct proof} (Sections~\ref{sec:laplace}, \ref{sec:twosided}, and~\ref{sec:cdf}). The coefficients are explicit and grow faster than every geometric sequence, which contradicts Lemma~\ref{lem:DMM}.
\item \emph{Proof by contradiction} (Sections~\ref{sec:onesided} and~\ref{sec:one}). The coefficients are not explicit enough. We assume that they grow at most geometrically and derive an exact identity that cannot hold.
\end{enumerate}
Figure~\ref{fig:growth} shows the growth of the coefficients in three cases, and Figure~\ref{fig:scheme} shows the structure of the proofs.
The lognormal Laplace transform (Section~\ref{sec:laplace}) is the simplest case. Its proof uses only Section~\ref{subsec:asymptotic}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}
\begin{axis}[width=12cm, height=6.4cm, xlabel={$n$}, ylabel={$|\text{coefficient of order }n|^{1/n}$}, xmin=0, xmax=41, ymin=0, ymode=normal, ymax=7, axis lines=left, grid=major, grid style={black!10}, legend style={at={(0.5,1.03)}, anchor=south, draw=none, fill=none, font=\footnotesize, legend cell align=left}, tick label style={font=\small}, label style={font=\small}]
\addplot[black, only marks, mark=o, mark size=1.7pt] coordinates {(1,0.3183) (3,0.6828) (5,0.7954) (7,0.8491) (9,0.8806) (11,0.9012) (13,0.9157) (15,0.9265) (17,0.9349) (19,0.9415) (21,0.9469) (23,0.9514) (25,0.9552) (27,0.9585) (29,0.9613) (31,0.9637) (33,0.9659) (35,0.9678) (37,0.9695) (39,0.9711)};
\addplot[black!65, only marks, mark=square*, mark size=1.5pt] coordinates {(1,0.2992) (2,0.9772) (3,1.2522) (5,1.9234) (6,2.3310) (7,2.4510) (9,2.8959) (10,3.2060) (11,3.2863) (13,3.6378) (14,3.8974) (15,3.9598) (17,4.2585) (18,4.4860) (19,4.5382) (21,4.8020) (22,5.0070) (23,5.0524) (25,5.2912) (26,5.4793) (27,5.5199) (29,5.7395) (30,5.9143) (31,5.9512) (33,6.1557) (34,6.3196) (35,6.3537) (37,6.5457) (38,6.7005) (39,6.7323)};
\addplot[closedcolor, only marks, mark=triangle*, mark size=2pt] coordinates {(1,0.6366) (2,0.8649) (3,1.0340) (4,1.6205) (5,1.7345) (6,1.4980) (7,1.8150) (8,2.0708) (9,2.1288) (10,2.0208) (11,2.0331) (12,2.2908) (13,2.3719) (14,2.3597) (15,2.1521) (16,2.3868) (17,2.5168) (18,2.5584) (19,2.5342) (20,2.2971) (21,2.5711) (22,2.6678) (23,2.7004) (24,2.6836) (25,2.5418) (26,2.6883) (27,2.7805) (28,2.8149) (29,2.8111) (30,2.7433) (31,2.7547) (32,2.8657) (33,2.9076) (34,2.9167) (35,2.8887) (36,2.6155) (37,2.9251) (38,2.9808) (39,3.0020) (40,2.9970)};
\legend{Cauchy: expansion at infinity, {$\alpha=\frac32$, $\beta=0$: expansion at infinity}, {$\alpha=1$, $\beta=1$: expansion at infinity after a shift}}
\end{axis}
\end{tikzpicture}
\caption{Growth of the coefficients of three expansions of stable densities. For the Cauchy distribution, the values remain bounded and the series converges for large $x$. In the two other cases, they tend to infinity and the series diverges for every $x$. Coefficients equal to $0$ are omitted.}\label{fig:growth}
\end{figure}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[
  font=\fontsize{8.3}{10.1}\selectfont,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\thinmuskip=3mu\medmuskip=4mu\thickmuskip=5mu},
  box/.style={draw=black!50, rounded corners=3pt, align=center, inner sep=3.5pt, minimum height=10mm, text width=40mm},
  analytic/.style={box, fill=green!12!white},
  certified/.style={box, draw=orange!70!black, fill=orange!13},
  literature/.style={box, fill=black!13},
  result/.style={box, draw=black, very thick, fill=green!7!white},
  open/.style={box, draw=red!55!black, dashed, fill=red!4},
  dependency/.style={-{Stealth[length=2mm]}, black!65, thick, rounded corners=3pt},
  heading/.style={font=\bfseries\fontsize{8.5}{10}\selectfont, text=black!65},
  panel/.style={draw=black!40, rounded corners=4pt, inner sep=6pt, fill=black!2}
]


\node[heading] at (0.0,1.00) {Tools (Sec.~\ref*{sec:tools})};
\node[heading] at (4.8,1.00) {Key steps};
\node[heading] at (9.6,1.00) {Results};
\node[literature] (dmm) at (0.00,-3.88) {\textbf{Divergent asymptotic series}\\
  van den Dries, Macintyre,\\ and Marker\\
  Lemma~\ref*{lem:DMM}};
\node[analytic] (lap) at (4.80,0.00) {\textbf{Laplace transforms}\\
  Moment series\\
  Section~\ref*{sec:laplace}};
\node[analytic] (two) at (4.80,-1.55) {\textbf{Two-sided densities, $\alpha\ne1$}\\
  Divergent series at $0$ or $\infty$\\
  Proposition~\ref*{prop:twosided}};
\node[analytic] (one) at (4.80,-3.10) {\textbf{One-sided densities}\\
  Divergent series\\
  Proposition~\ref*{prop:onesided}};
\node[analytic] (idx) at (4.80,-4.65) {\textbf{Index $\alpha=1$}\\
  Divergent series at $\infty$\\
  Proposition~\ref*{prop:one}};
\node[analytic] (cdf) at (4.80,-6.20) {\textbf{Distribution functions}\\
  and quantile functions\\
  Section~\ref*{sec:cdf}};
\node[analytic] (four) at (4.80,-7.75) {\textbf{Fourier transform}\\
  Analytic continuation\\
  Section~\ref*{sec:dfinite}};
\node[result] (thmB) at (9.60,0.00) {\textbf{Laplace transforms}\\
  Exponential moment needed\\
  Theorem~\ref*{thm:B}, Corollary~\ref*{cor:LN}};
\node[result] (thmA) at (9.60,-3.10) {\textbf{Stable densities}\\
  Gauss, Cauchy, L\'evy only\\
  Theorem~\ref*{thm:A}};
\node[result] (corcdf) at (9.60,-6.20) {\textbf{Distribution functions}\\
  Cauchy only\\
  Corollary~\ref*{cor:cdf}};
\node[result] (dfin) at (9.60,-7.75) {\textbf{D-finiteness}\\
  $\alpha\in\Q$, and $\alpha\ne1$ or $\beta=0$\\
  Theorem~\ref*{thm:dfinite}};
\node[analytic] (sib) at (0.00,-9.30) {\textbf{Rational growth orders}\\
  Proof from Maillet's theorem\\
  Theorem~\ref*{thm:gevrey}};
\node[analytic] (tel) at (4.80,-9.30) {\textbf{Growth of the coefficients}\\
  $(n!)^{\alpha-1}$ or $(n!)^{1/\alpha-1}$\\
  Section~\ref*{sec:ade}};
\node[result] (ade) at (9.60,-9.30) {\textbf{Nonlinear equations}\\
  Same criterion as above\\
  Theorem~\ref*{thm:ade}, Corollary~\ref*{cor:weibull}};
\node[result] (larger) at (9.60,-10.85) {\textbf{A larger structure}\\
  Same results in $\Rans$\\
  Proposition~\ref*{prop:larger}};
\coordinate (panel0) at ($(thmA.east)+(0.5,0)$);
\begin{scope}[on background layer]
  \node[panel, fit=(thmB)(thmA)(corcdf)(dfin)(ade)(larger)(panel0)] {};
  \draw[dependency] (dmm.east) -- ++(0.4,0) |- (lap.west);
  \draw[dependency] (dmm.east) -- ++(0.4,0) |- (two.west);
  \draw[dependency] (dmm.east) -- ++(0.4,0) |- (one.west);
  \draw[dependency] (dmm.east) -- ++(0.4,0) |- (idx.west);
  \draw[dependency] (dmm.east) -- ++(0.4,0) |- (cdf.west);
  \draw[dependency] (lap) -- (thmB);
  \draw[dependency] (two.east) -- ++(0.4,0) |- (thmA.west);
  \draw[dependency] (one) -- (thmA);
  \draw[dependency] (idx.east) -- ++(0.4,0) |- (thmA.west);
  \draw[dependency] (cdf) -- (corcdf);
  \draw[dependency] (thmA) -- (corcdf);
  \draw[dependency] (four) -- (dfin);
  \draw[dependency] (sib) -- (tel);
  \draw[dependency] (tel) -- (ade);
  \draw[dependency] (dfin) -- (ade);
  \draw[dependency] ([yshift=-2mm]corcdf.east) -- ++(0.28,0) |- ([yshift=2mm]larger.east);
  \draw[dependency] (thmA.east) -- ++(0.42,0) |- (larger.east);
  \draw[dependency] (thmB.east) -- ++(0.42,0) |- (larger.east);
\end{scope}
\begin{scope}[shift={(-1.90,-7.06)}, every node/.style={font=\fontsize{8}{9.5}\selectfont, anchor=west}]
  \draw[draw=black, very thick, fill=green!7!white, rounded corners=1pt] (0,1.57) rectangle ++(0.28,0.24);
  \node at (0.4,1.69) {Result of the paper};
  \draw[draw=black!50, fill=green!12!white, rounded corners=1pt] (0,1.15) rectangle ++(0.28,0.24);
  \node at (0.4,1.27) {Analytical step};
  \draw[draw=black!50, fill=black!13, rounded corners=1pt] (0,0.73) rectangle ++(0.28,0.24);
  \node at (0.4,0.85) {Literature};
  \draw[dependency] (0,0.43) -- ++(0.56,0);
  \node at (0.65,0.43) {Used in the proof};
\end{scope}
\end{tikzpicture}
\caption{Structure of the proofs. Each arrow points from a statement to a step or a result whose proof uses it. The proof of Theorem~\ref{thm:ade} also uses the expansions of Lemma~\ref{lem:exp} and of Section~\ref{sec:one}.}
\label{fig:scheme}
\end{figure}

Section~\ref{sec:tools} gathers the necessary tools on o-minimal structures, asymptotic series, contour integration, the Gamma function, Borel transforms, and basic properties of stable densities. Section~\ref{sec:laplace} proves Theorem~\ref{thm:B} and Corollary~\ref{cor:LN}. Sections~\ref{sec:twosided}, \ref{sec:onesided}, and~\ref{sec:one} establish Theorem~\ref{thm:A} in the two-sided ($\alpha\ne1$), one-sided ($\alpha<1$, $\beta=1$), and index-one ($\alpha=1$, $\beta>0$) regimes, respectively. Section~\ref{sec:cdf} deduces Corollary~\ref{cor:cdf} for distribution and quantile functions. Section~\ref{sec:dfinite} turns to differential finiteness and proves Theorem~\ref{thm:dfinite}. Section~\ref{sec:ade} treats algebraic differential equations and proves Theorem~\ref{thm:ade} and Corollary~\ref{cor:weibull}. Finally, Section~\ref{sec:larger} extends the definability obstructions to the larger o-minimal structure $\Rans$ and shows that the method does not apply to a structure that contains the Gamma function. Throughout, $\defeq$ denotes equality by definition. Table~\ref{tab:notation} collects the symbols used across several sections; other notation is local to the section or proof in which it is introduced.

\begin{table}[!htb]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm} >{\raggedright\arraybackslash}p{11.6cm}@{}}
\toprule
$\PP$, $\EE$ & probability, expectation\\
$S_\alpha(\beta)$, $\varphi$, $f$ & stable distribution of index $\alpha$ and skewness $\beta$, its characteristic function~\eqref{eq:cf}, and its density\\
$\Phi$ & standard normal distribution function\\
$\cD$ & class of functions with a closed form (Definition~\ref{def:closed})\\
$\theta$, $\nu$ & $\theta\defeq\arctan(\beta\tan\frac{\pi\alpha}2)$ and $\nu\defeq1/\cos\theta$, for $\alpha\ne1$\\
$\gamma$ & $\gamma\defeq1/(1-\alpha)$, for $\alpha<1$ (Section~\ref{sec:onesided})\\
$\kappa$ & $\kappa\defeq2\beta/\pi$, for $\alpha=1$ (Section~\ref{sec:one})\\
$a_n$, $b_n$, $d_n$, $c_n$ & expansion coefficients in Sections~\ref{sec:twosided} (for $\alpha>1$ and $\alpha<1$), \ref{sec:onesided}, and~\ref{sec:one}\\
$\Gamma$, $\St$ & Gamma function, Stirling's series~\eqref{eq:stirling}\\
$H$, $K$, $e_n$ & entire functions and coefficients in Section~\ref{subsec:proof-ade}, Case~3\\
$\widehat L$ & Borel transform of a formal series $L$ (Section~\ref{subsec:borel})\\
$C$ & positive constant, which may vary from one statement to another\\
\bottomrule
\end{tabular}
\caption{Notation used across multiple sections.}
\label{tab:notation}
\end{table}

\section{Tools}\label{sec:tools}

\subsection{Definable sets and o-minimal structures}\label{subsec:omin}

This subsection explains the model-theoretic content of Theorem~\ref{thm:DMM94}. The idea is to work with sets rather than syntactic expressions: a function is determined by its graph, and standard constructions on functions correspond to set-theoretic operations on graphs, namely unions, intersections, complements, and coordinate projections. Starting from the graphs of a few basic functions, one considers the entire hierarchy of sets generated by these operations.

\begin{definition}[Structure]\label{def:structure}
A \emph{structure} on $\R$ is a family $\cS\defeq(\cS_m)_{m\ge1}$, where $\cS_m$ is a collection of subsets of $\R^m$, such that for every $m$:
\begin{enumerate}
\item if $M,M'\in\cS_m$, then $M\cup M'$, $M\cap M'$, and $\R^m\setminus M$ belong to $\cS_m$;
\item if $M\in\cS_m$, then $M\times\R$ and $\R\times M$ belong to $\cS_{m+1}$;
\item if $M\in\cS_{m+1}$, then its projection $\{x\in\R^m:(x,y)\in M\text{ for some }y\in\R\}$ belongs to $\cS_m$;
\item $\cS_m$ contains the diagonals $\{x\in\R^m:x_i=x_j\}$ for $1\le i<j\le m$; moreover, $\cS_1$ contains all singletons $\{a\}$ ($a\in\R$), $\cS_2$ contains $\{(x,y):x<y\}$, and $\cS_3$ contains the graphs of addition and multiplication.
\end{enumerate}
A set is \emph{definable} in $\cS$ if it belongs to some $\cS_m$, and a function is definable in $\cS$ if its graph is definable. The structure \emph{generated} by a family of functions is the smallest structure in which they are all definable.
\end{definition}

These closure axioms admit a direct logical interpretation: intersection corresponds to ``and'', union to ``or'', complement to ``not'', and projection to ``there exists''. A set is therefore definable if and only if it can be specified by a first-order formula built from these connectives, the basic functions, real constants, $=$, and $<$. In particular, the inverse of an injective definable function $F$ is definable because its graph is $\{(y,x):y=F(x)\}$, and the derivative of a differentiable definable function is definable because the $\varepsilon$--$\delta$ definition of the derivative is expressible by a first-order formula.

\begin{definition}[o-minimal structure]\label{def:omin}
A structure $\cS$ is \emph{o-minimal} if every set in $\cS_1$ is a finite union of points and open intervals.
\end{definition}

The prefix ``o'' stands for ``order'': the definable subsets of the real line are those definable from the linear order alone. Although this requirement governs only subsets of $\R$, it imposes strong regularity in every dimension; see van den Dries~\cite{Dries1998}. In particular, every definable function $F$ of one variable is continuous and piecewise monotone on a finite partition of its domain into points and open intervals, and thus admits a finite or infinite limit at every endpoint of its domain; infinite oscillations are impossible.

The structure $\Ran$ is generated by $\exp$ together with all restricted analytic functions. The first part of Theorem~\ref{thm:DMM94} (term representation) asserts that any one-variable function definable by a formula involving quantifiers is, piecewise on finitely many pieces, given by an explicit expression without quantifiers as in Definition~\ref{def:closed}. More precisely, \cite[Corollary~4.7]{DMM1994} produces finitely many expressions such that at each point the function coincides with at least one of them; the set of points where a given expression agrees with the function is definable, and by o-minimality (the second part of Theorem~\ref{thm:DMM94}) it is a finite union of points and intervals.

\emph{The sine function.} In an o-minimal structure, $\sin$ cannot be definable on an unbounded interval because its zero set has infinitely many isolated points. Any structure in which it is definable contains $\pi\Z\cap\cointerval{a}{\infty}$ or $\pi\Z\cap\ocinterval{-\infty}{a}$ for some $a\in\R$, and hence defines $\Z$. Once $\Z$ is definable alongside addition and multiplication, \emph{every} Borel subset of every $\R^m$ becomes definable; see Kechris~\cite[37.6]{Kechris1995} and Miller~\cite{Miller2005}. There is thus no intermediate regime: adjoining $\sin$ on $\R$ moves directly from a tame structure with finitely many oscillations to one in which all Borel functions are definable.

\subsection{Asymptotic series and convergent series}\label{subsec:asymptotic}

Let $(a_n)_{n\ge0}$ be a sequence of real numbers. The expression $\sum_{n\ge0}a_ny^{-n}$ is a \emph{formal series}: it records the sequence $(a_n)$ without any assumption of convergence.

\begin{definition}\label{def:asymptotic}
A function $F$ has the \emph{asymptotic expansion} $\sum_{n\ge0}a_ny^{-n}$ at $\infty$, written $F(y)\sim\sum_{n\ge0}a_ny^{-n}$, if for every integer $N\ge1$,
\[
F(y)=\sum_{n<N}a_ny^{-n}+O(y^{-N})\qquad(y\to\infty).
\]
\end{definition}

The coefficients $a_n$ are uniquely determined by $F$. Asymptotic expansions at $0^+$ in powers of $x$ are defined analogously via $x=1/y$. In an asymptotic expansion, $N$ is held fixed as $y\to\infty$, whereas in a convergent series $y$ is fixed as $N\to\infty$. Consequently, an asymptotic series may diverge for every $y$, depending on how rapidly its coefficients grow.

\begin{definition}\label{def:geometric}
A sequence $(a_n)$ \emph{grows at most geometrically} if there exists a constant $C$ such that $|a_n|\le C^n$ for all $n\ge1$.
\end{definition}

By Cauchy's root test, geometric growth is equivalent to the convergence of $\sum_{n\ge0}a_n\rho^n$ for some $\rho>0$, i.e., convergence of $\sum_{n\ge0}a_ny^{-n}$ for sufficiently large $y$.

\begin{example}\label{ex:euler}
Let $F(y)\defeq\int_0^\infty\frac{e^{-\xi}}{1+\xi/y}\dd\xi$ for $y>0$. For $w\ge0$, the geometric sum satisfies $\big|\frac1{1+w}-\sum_{n<N}(-w)^n\big|\le w^N$. Setting $w=\xi/y$ and using $\int_0^\infty\xi^ne^{-\xi}\dd\xi=n!$ gives
\[
F(y)\sim\sum_{n\ge0}(-1)^n\,n!\,y^{-n}\qquad(y\to\infty).
\]
Although $F$ is smooth on $\oointerval{0}{\infty}$ and partial sums accurately approximate $F(y)$ for large $y$, this series diverges for every $y$.
\end{example}

The following result is the central tool of the paper.

\begin{lemma}[van den Dries, Macintyre, and Marker {\cite[Corollary~5.5]{DMM1997}}]\label{lem:DMM}
Let $F\in\cD$ be defined on an interval $\oointerval{y_0}{\infty}$. If $F(y)\sim\sum_{n\ge0}a_ny^{-n}$, then $(a_n)$ grows at most geometrically.
\end{lemma}

The analogous statement holds at $0^+$ via $x=1/y$. In particular, the Euler integral of Example~\ref{ex:euler} does not belong to $\cD$.

The proof of Proposition~\ref{prop:larger} gives a second proof of Lemma~\ref{lem:DMM} from the theorem of Rolin, Servi, and Speissegger~\cite{RSS2024}, since $\Rans$ contains $\Ran$. The mechanism of Lemma~\ref{lem:DMM} is the following: restricted analytic functions, $\exp$, and $\log$ are locally represented by convergent power series, and finite combinations of convergent series under algebraic operations, inversion, and composition remain convergent. The main difficulty, resolved in~\cite{DMM1997}, is separating purely algebraic power terms from exponential and logarithmic contributions such as $e^{-y}$ or $\log y$. Soufflet~\cite[Theorem~2.5]{Soufflet2002} established a broader theorem at $0^+$ accommodating expansions in real powers of $x$ and iterated logarithms.

Lemma~\ref{lem:DMM} thus converts a structural question about closed-form representations into an analytic question about coefficient growth, guiding us to seek asymptotic expansions whose coefficients grow factorially.

\subsection{Complex analysis preliminaries}\label{subsec:complex}

Throughout this subsection the variables $t$ and $\zeta$ are complex.

\emph{Analytic functions.} A function is \emph{analytic} on an open set if near each point $t_0$ it is the sum of a convergent power series in $t-t_0$, and \emph{entire} if it is analytic on all of $\C$. The Taylor series at $0$ of an entire function converges everywhere on $\C$; conversely, if $\sum_{n\ge0}\ell_nt^n$ converges for all $t\in\C$, its sum is entire. In particular, if $(a_n)$ grows at most geometrically, then $\sum_{n\ge0}a_nt^n/n!$ is entire because $\sum C^n|t|^n/n!<\infty$. A limit of analytic functions that is uniform on compact subsets is analytic, and two analytic functions on a connected open set that share the same Taylor series at one point coincide identically.

\emph{Poles.} A point $t_0$ is a \emph{pole} of $F$ if $F$ is analytic on a punctured neighborhood of $t_0$ and $|F(t)|\to\infty$ as $t\to t_0$; it is \emph{simple} if $(t-t_0)F(t)$ has a finite nonzero limit. For instance, $1/(e^t-1)$ has simple poles at $2\pi ik$, $k\in\Z$. A function analytic except for isolated poles is \emph{meromorphic}. An entire function has no poles. This fact yields the contradiction in Section~\ref{sec:onesided}.

\emph{Powers and logarithms.} On the slit plane $\C\setminus\ocinterval{-\infty}{0}$, writing $t=|t|e^{i\psi}$ with $-\pi<\psi<\pi$, we take the principal branches $\arg t\defeq\psi$, $\log t\defeq\log|t|+i\psi$, and $t^a\defeq e^{a\log t}$.

\emph{Path integrals.} If $\mathcal C$ is a piecewise smooth path parameterized by $r\mapsto\zeta(r)$ on an interval, then
\[
\int_{\mathcal C}F(\zeta)\dd\zeta\defeq\int F(\zeta(r))\,\zeta'(r)\dd r .
\]
In particular, the integral of a derivative $F'$ equals the difference of the values of $F$ at the endpoints. By \emph{Cauchy's theorem}, the integral of an analytic function is unchanged under continuous deformation of the path with fixed endpoints inside its domain of analyticity. We use this principle to rotate a half-line of integration (Figure~\ref{fig:contours}, left).

\begin{lemma}[Rotation of a half-line]\label{lem:rotation}
Let $0<\delta\le\frac\pi2$. Let $F$ be continuous on the sector $\{t:t=0\text{ or }-\delta\le\arg t\le0\}$ and analytic in its interior. If $|F(t)|\le Ce^{-c|t|^a}$ on this sector for some constants $C,c,a>0$, then
\[
\int_0^\infty F(t)\dd t=e^{-i\delta}\int_0^\infty F(\rho e^{-i\delta})\dd\rho .
\]
\end{lemma}
\begin{proof}
By Cauchy's theorem, the integral of $F$ from $0$ to $\rho_0$ along the real axis equals the integral along the segment from $0$ to $\rho_0e^{-i\delta}$ plus the integral along the circular arc from $\rho_0e^{-i\delta}$ to $\rho_0$. Since the arc has length $\delta\rho_0$, its contribution is bounded in modulus by $\delta\rho_0\,Ce^{-c\rho_0^a}$, which vanishes as $\rho_0\to\infty$.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize,>={Stealth[length=5pt]}]
\begin{scope}
\draw[black!45] (-0.6,0)--(5.2,0) (0,-2.6)--(0,0.8);
\draw[line width=1.1pt,->] (0,0)--(2.4,0); \draw[line width=1.1pt] (2.4,0)--(4.2,0);
\draw[closedcolor,line width=1.1pt,->] (0,0)--(-28:2.4); \draw[closedcolor,line width=1.1pt] (-28:2.4)--(-28:4.2);
\draw[dashed,->] (-28:4.2) arc (-28:-12:4.2); \draw[dashed] (-12:4.2) arc (-12:0:4.2);
\draw (1.1,0) arc (0:-28:1.1); \node at (-14:1.35) {$\delta$};
\node[above] at (4.2,0) {$\rho_0$};
\node[below] at (-28:4.35) {$\rho_0e^{-i\delta}$};
\node[above left] at (0,0) {$0$};
\end{scope}
\begin{scope}[xshift=10.8cm,yshift=-0.9cm]
\draw[black!45] (-0.1,-1.5)--(-0.1,1.6);
\draw[black!45] (-0.1,0)--(1.8,0);
\draw[line width=2pt,black!30] (-4.1,0)--(-0.1,0);
\draw[closedcolor,line width=1.1pt] (-4.1,-0.45)--(-0.1,-0.45) arc (-90:90:0.45)--(-4.1,0.45);
\draw[closedcolor,line width=1.1pt,->] (-4.1,-0.45)--(-2.1,-0.45);
\draw[closedcolor,line width=1.1pt,->] (-0.1,0.45)--(-2.1,0.45);
\fill (-0.1,0) circle (1.4pt); \node[below right=-1pt] at (-0.12,0.02) {$0$};
\node[above] at (-2.6,0.5) {$\cH$};
\node[left] at (-4.1,0) {$-\infty$};
\end{scope}
\end{tikzpicture}
\caption{Left: deformation of the positive real axis $\oointerval{0}{\infty}$ onto the orange ray $\rho e^{-i\delta}$; the integral along the dashed circular arc vanishes as $\rho_0\to\infty$. Right: the Hankel contour $\cH$ enters from $-\infty$ below the branch cut $\ocinterval{-\infty}{0}$, encircles the origin positively, and returns to $-\infty$ above the cut.}
\label{fig:contours}
\end{figure}

\subsection{The Gamma function}\label{subsec:gamma}

For $\Ree a>0$, define $\Gamma(a)\defeq\int_0^\infty\xi^{a-1}e^{-\xi}\dd\xi$, so that $\Gamma(a+1)=a\,\Gamma(a)$ and $\Gamma(n+1)=n!$. Substituting $\xi=zy$ yields
\begin{equation}\label{eq:gammaint}
\int_0^\infty y^{a-1}e^{-zy}\dd y=\Gamma(a)\,z^{-a}\qquad(\Ree a>0)
\end{equation}
for $z>0$, and hence for all $\Ree z>0$ by analytic continuation. The functional equation $\Gamma(a)=\Gamma(a+1)/a$ extends $\Gamma$ meromorphically to $\C$ with simple poles at $0,-1,-2,\dots$ and no zeros; thus $1/\Gamma$ is entire. We recall four standard properties; see~\cite[Chapter~5]{DLMF}.

\emph{Stirling's series.} Let $B_2=\frac16$, $B_4=-\frac1{30},\dots$ be the Bernoulli numbers, defined by $\frac\tau{e^\tau-1}=1-\frac\tau2+\sum_{n\ge1}B_{2n}\frac{\tau^{2n}}{(2n)!}$, and let $\St$ denote the formal series
\begin{equation}\label{eq:stirling}
\St(z)\defeq\sum_{n\ge1}\frac{B_{2n}}{2n(2n-1)}\,z^{1-2n} .
\end{equation}
Then, as $z\to\infty$,
\begin{equation}\label{eq:loggamma}
\log\Gamma(1+z)\sim\big(z+\tfrac12\big)\log z-z+\tfrac12\log(2\pi)+\St(z) .
\end{equation}

\emph{Growth.} By~\eqref{eq:loggamma}, $\log\Gamma(\lambda n+b)=\lambda n\log n+O(n)$ for all $\lambda>0$ and $b\in\R$. Consequently, whenever $\lambda>1$, the ratio $\Gamma(\lambda n+b)/n!$ grows faster than any geometric sequence.

\emph{Duplication formula.} $\Gamma(z)\,\Gamma(z+\frac12)=2^{1-2z}\sqrt\pi\,\Gamma(2z)$.

\emph{Hankel's formula.} Let $\cH$ be the \emph{Hankel contour} depicted on the right of Figure~\ref{fig:contours}. For every $a\in\C$,
\begin{equation}\label{eq:hankel}
\frac1{\Gamma(a)}=\frac1{2\pi i}\int_\cH e^\zeta\,\zeta^{-a}\dd\zeta .
\end{equation}
The integral converges rapidly because $|e^\zeta|=e^{\Ree\zeta}$ decays exponentially along both unbounded rays of $\cH$. The contour cannot be closed across the negative real axis, where $\zeta^{-a}$ jumps across the branch cut whenever $a\notin\Z$.

\subsection{The Borel transform}\label{subsec:borel}

A formal series with factorially growing coefficients diverges everywhere. The Borel transform divides its coefficients by factorials so as to restore convergence.

\begin{definition}\label{def:borel}
Let $L=\sum_{n\ge1}\ell_np^{-n}$ be a formal series in $p^{-1}$ without constant term. Its \emph{Borel transform} is the formal series
\[
\widehat L(\tau)\defeq\sum_{n\ge1}\ell_n\,\frac{\tau^{n-1}}{(n-1)!} .
\]
\end{definition}

The factorial normalization reflects the Laplace transform: $\int_0^\infty e^{-p\tau}\frac{\tau^{n-1}}{(n-1)!}\dd\tau=p^{-n}$ by~\eqref{eq:gammaint}, so the Borel transform acts termwise as the formal inverse Laplace transform. In Example~\ref{ex:euler}, the series $\sum_{n\ge0}(-1)^nn!\,p^{-n-1}$ has Borel transform $\sum_{n\ge0}(-\tau)^n=\frac1{1+\tau}$; dividing out the factorials leaves behind a simple pole at $\tau=-1$. This illustrates the general principle: the coefficients of $L$ grow at most geometrically only if $\widehat L$ is entire, whereas any pole of $\widehat L$ certifies that $L$ diverges.

We shall use two standard properties.

\emph{Products.} The \emph{convolution} of two functions is $(u*v)(\tau)\defeq\int_0^\tau u(\tau')\,v(\tau-\tau')\dd\tau'$. Since $\int_0^\tau\frac{\tau'^{m-1}}{(m-1)!}\frac{(\tau-\tau')^{n-1}}{(n-1)!}\dd\tau'=\frac{\tau^{m+n-1}}{(m+n-1)!}$, the Borel transform sends the formal product $LL'$ to $\widehat L*\widehat{L'}$.

\emph{Watson's lemma} \cite[\S2.3(ii)]{DLMF}. Let $u$ be a function on $\oointerval{0}{\infty}$ such that $\int_0^\infty e^{-p_0\tau}|u(\tau)|\dd\tau<\infty$ for some $p_0>0$, and let $\lambda>0$. If $u(\tau)=\tau^{\lambda-1}\sum_{n\ge0}\ell_n\tau^n$ for small $\tau$ with a convergent series, then term-by-term integration gives an asymptotic expansion as $p\to\infty$:
\begin{equation}\label{eq:watson}
\int_0^\infty e^{-p\tau}u(\tau)\dd\tau\sim\sum_{n\ge0}\ell_n\,\Gamma(n+\lambda)\,p^{-n-\lambda} .
\end{equation}
When $\lambda=1$, this says that the Borel transform of the asymptotic series on the right is the Taylor series of $u$ at $0$.

\subsection{The density of a stable distribution}\label{subsec:density}

Let $f$ be the density of $S_\alpha(\beta)$. Because the characteristic function~\eqref{eq:cf} is integrable and satisfies $\varphi(-t)=\overline{\varphi(t)}$, Fourier inversion yields
\begin{equation}\label{eq:inversion}
f(x)=\frac1{2\pi}\int_{-\infty}^\infty e^{-itx}\varphi(t)\dd t=\frac1\pi\Ree\int_0^\infty e^{-itx}\varphi(t)\dd t .
\end{equation}

\emph{Reductions.} If $X$ has density $f$, then $\sigma X+\mu$ has density $\frac1\sigma f(\frac{x-\mu}\sigma)$, which belongs to $\cD$ if and only if $f$ does. It therefore suffices to treat the normalized distributions $S_\alpha(\beta)$. Furthermore, by~\eqref{eq:cf}, if $X\sim S_\alpha(\beta)$ then $-X\sim S_\alpha(-\beta)$, so we may assume without loss of generality that $\beta\ge0$.

\emph{Notation for $\alpha\ne1$.} Set
\begin{equation}\label{eq:theta}
\theta\defeq\arctan\Big(\beta\tan\frac{\pi\alpha}2\Big)\in\Big(-\frac\pi2,\frac\pi2\Big),\qquad \nu\defeq\frac1{\cos\theta}\ge1 .
\end{equation}
Since $1-i\tan\theta=\nu e^{-i\theta}$, the characteristic function~\eqref{eq:cf} becomes
\begin{equation}\label{eq:cftheta}
\varphi(t)=\exp\big(-\nu e^{-i\theta}t^\alpha\big)\qquad(t>0),
\end{equation}
which extends analytically to the slit plane $t\in\C\setminus\ocinterval{-\infty}{0}$.

\emph{Location of the obstruction.} Theorem~\ref{thm:A} concerns definability of $f$ on the entire real line; locally on compact intervals, there is no obstruction away from the origin.

\begin{proposition}\label{prop:local}
The density of $S_\alpha(\beta)$ is real-analytic near every point of $\R$ when $\alpha\ge1$, and near every point of $\R\setminus\{0\}$ when $\alpha<1$. Consequently, its restriction to any compact interval \textup{(}not containing $0$ if $\alpha<1$\textup{)} belongs to $\cD$.
\end{proposition}
\begin{proof}
The second assertion follows directly from the first, since any such restriction becomes a restricted analytic function after an affine change of scale. If $\alpha>1$, then $|\varphi(t)|=e^{-|t|^\alpha}$, so the first integral in~\eqref{eq:inversion} converges uniformly on compact subsets of $\C$ and $f$ is entire. If $\alpha=1$ and $\beta=0$, then $f(x)=1/(\pi(1+x^2))$; if $\alpha=1$ and $\beta>0$, then $f$ is entire by~\eqref{eq:rep} below, since the superlinear decay $e^{-\kappa\tau\log\tau}$ dominates $e^{-x\tau}$ on compact subsets of $\C$.

Now suppose $\alpha<1$ and $x_0>0$, and put $I(x)\defeq\int_0^\infty e^{-itx}\varphi(t)\dd t$ for $x>0$. Choose $\delta>0$ such that $|\theta|+\alpha\delta<\frac\pi2$. On the sector $-\delta\le\arg t\le0$, we have $|e^{-itx}|\le1$ and, by~\eqref{eq:cftheta}, $|\varphi(t)|\le e^{-c|t|^\alpha}$ for some constant $c>0$. Lemma~\ref{lem:rotation} allows us to deform $\oointerval{0}{\infty}$ onto the ray $t=\rho e^{-i\delta}$. Along this ray, $|e^{-itx}|=e^{-\rho x\sin\delta}$ for $x>0$, and hence $|e^{-itx}|\le e^{-\rho x_0\sin(\delta)/2}$ for complex $x$ sufficiently close to $x_0$. The rotated integral therefore converges uniformly near $x_0$, showing that $I$ is analytic there. Since $x\mapsto\overline{I(\overline x)}$ is also analytic and $f(x)=\frac1{2\pi}\big(I(x)+\overline{I(\overline x)}\big)$ on $\R$, $f$ is real-analytic near $x_0$. The case $x_0<0$ follows identically by rotating the ray in the opposite direction.
\end{proof}

Accordingly, the obstruction to membership in $\cD$ must be detected near $\infty$ when $\alpha\ge1$, and near $0$ when $\alpha<1$. Indeed, for $\alpha<1$ there is no obstruction at $\infty$: as recalled in Lemma~\ref{lem:exp}(a) below (see~\cite{Bergstrom1952,Zolotarev1986}), $f(x)$ is represented on all of $\oointerval{0}{\infty}$ by a convergent series in the powers $x^{-\alpha n-1}$, $n\ge1$.

\section{Laplace transforms}\label{sec:laplace}

\subsection{The lognormal Laplace transform}

Let $X\defeq e^Z$, where $Z$ is a standard Gaussian random variable. Then $X$ is lognormal, with moments $\EE[X^n]=\EE[e^{nZ}]=e^{n^2/2}$. Expanding the exponential formally yields
\begin{equation}\label{eq:LNseries}
\EE[e^{-sX}]\sim\sum_{n\ge0}\frac{(-1)^n}{n!}\,e^{n^2/2}\,s^n\qquad(s\to0^+).
\end{equation}
As the proof below verifies, \eqref{eq:LNseries} is an asymptotic expansion. Because $e^{n^2/2}/n!$ grows faster than any geometric sequence, the series diverges for every $s\ne0$, and Lemma~\ref{lem:DMM} immediately implies that $s\mapsto\EE[e^{-sX}]$ is not in $\cD$. The proof of Theorem~\ref{thm:B} follows the same argument.

\subsection{Proofs of Theorem~\ref{thm:B} and Corollary~\ref{cor:LN}}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
(i) For $w\ge0$ and any integer $N\ge1$, Taylor's formula gives $\big|e^{-w}-\sum_{n<N}\frac{(-w)^n}{n!}\big|\le\frac{w^N}{N!}$. Setting $w=sX$ and taking expectations, we obtain
\[
\Big|\EE[e^{-sX}]-\sum_{n<N}\frac{(-1)^n\EE[X^n]}{n!}\,s^n\Big|\le\frac{\EE[X^N]}{N!}\,s^N\qquad(s>0),
\]
which establishes an asymptotic expansion at $0^+$. Suppose that $s\mapsto\EE[e^{-sX}]$ belongs to $\cD$ on $\oointerval{0}{\varepsilon}$. By Lemma~\ref{lem:DMM} at $0^+$, there exists $\rho>0$ such that $\sum_{n\ge0}\EE[X^n]\rho^n/n!<\infty$. Since every summand is nonnegative, Tonelli's theorem permits exchanging summation and expectation:
\[
\EE[e^{\rho X}]=\sum_{n\ge0}\frac{\EE[X^n]}{n!}\,\rho^n<\infty .
\]
Thus $X$ has a finite exponential moment. Conversely, if $\EE[e^{rX}]<\infty$ for some $r>0$, then $s\mapsto\EE[e^{-sX}]$ extends to an analytic function on the disc $|s|<r$, so its restriction to $\oointerval{0}{\frac r2}$ is a restricted analytic function after rescaling and hence belongs to $\cD$.

(ii) Using the bound $\big|\cos w-\sum_{n<N}(-1)^n\frac{w^{2n}}{(2n)!}\big|\le\frac{w^{2N}}{(2N)!}$ for all $w\in\R$, the same argument shows that if $t\mapsto\EE[\cos(tX)]$ belongs to $\cD$ on $\oointerval{0}{\varepsilon}$, then there exists $\rho>0$ such that
\[
\EE[\cosh(\rho X)]=\sum_{n\ge0}\frac{\EE[X^{2n}]}{(2n)!}\,\rho^{2n}<\infty .
\]
Since $e^{\rho|X|}\le2\cosh(\rho X)$, the variable $X$ has a finite exponential moment. The converse follows as in~(i).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:LN}]
Both the nondegenerate lognormal distribution and any Weibull distribution with shape parameter less than $1$ have finite moments of all orders yet no finite exponential moment. By Minkowski's inequality, all moments of $X+Y$ remain finite, while nonnegativity of $Y$ implies $\EE[e^{r(X+Y)}]\ge\EE[e^{rX}]=\infty$ for every $r>0$. Theorem~\ref{thm:B} therefore applies to $X+Y$.
\end{proof}

\section{Explicit cases and two-sided stable densities with \texorpdfstring{$\alpha\ne1$}{alpha different from 1}}\label{sec:twosided}

The Gaussian, Cauchy, and L\'evy densities from Section~\ref{subsec:stable} all belong to $\cD$ (for the L\'evy distribution, the line is partitioned into $\ocinterval{-\infty}{0}$, where $f$ vanishes, and $\oointerval{0}{\infty}$). By the reductions of Section~\ref{subsec:density}, to prove Theorem~\ref{thm:A} it remains to exclude all other pairs $(\alpha,\beta)$ with $0\le\beta\le1$. We begin with the two-sided regimes where $\alpha\ne1$ and the expansion coefficients can be evaluated explicitly:
\begin{itemize}
\item $1<\alpha<2$, where expanding $\varphi$ in powers of $t^\alpha$ inside~\eqref{eq:inversion} yields an asymptotic expansion of $f$ at $\infty$;
\item $0<\alpha<1$ and $0\le\beta<1$, where expanding $e^{-itx}$ in powers of $x$ yields an asymptotic expansion of $f$ at $0^+$.
\end{itemize}
These expansions go back to Bergstr\"om~\cite{Bergstrom1952} and Zolotarev~\cite{Zolotarev1986}. We include short proofs, which give the coefficients explicitly as functions of $\beta$.

\begin{lemma}\label{lem:exp}
Let $\theta$ and $\nu$ be as in~\eqref{eq:theta}, and set $\omega\defeq\frac{\pi\alpha}2+\theta$ and $\chi\defeq\frac\pi2-\frac\theta\alpha$.
\begin{enumerate}
\item[\textup{(a)}] If $1<\alpha<2$, then for every integer $N\ge1$, as $x\to\infty$,
\[
f(x)=\sum_{1\le n<N}a_n\,x^{-\alpha n-1}+O(x^{-\alpha N-1}),\qquad
a_n\defeq\frac{(-1)^{n-1}\nu^n}\pi\,\frac{\Gamma(\alpha n+1)}{n!}\,\sin(n\omega) .
\]
For $0<\alpha<1$, the series with the same coefficients $a_n$ converges absolutely and equals $f(x)$ for every $x>0$.
\item[\textup{(b)}] If $0<\alpha<1$, then for every integer $N\ge1$, as $x\to0^+$,
\[
f(x)=\sum_{n<N}b_n\,x^n+O(x^N),\qquad
b_n\defeq\frac{\nu^{-(n+1)/\alpha}}{\pi\alpha}\,\frac{\Gamma(\frac{n+1}\alpha)}{n!}\,\sin((n+1)\chi) .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Choose $\delta>0$ such that $|\theta|+\alpha\delta<\frac\pi2$. For $-\delta\le\arg t\le0$, the argument of $w\defeq\nu e^{-i\theta}t^\alpha$ lies in $[-\theta-\alpha\delta,-\theta]$, so $\Ree w\ge c|t|^\alpha$ for a constant $c>0$, while $|e^{-itx}|\le1$ for $x>0$. By Lemma~\ref{lem:rotation}, the integral in~\eqref{eq:inversion} may be rotated onto the ray $t=\rho e^{-i\delta}$, where $|e^{-itx}|=e^{-\rho x\sin\delta}$. Since $\big|e^{-w}-\sum_{n<N}\frac{(-w)^n}{n!}\big|\le\frac{|w|^N}{N!}$ whenever $\Ree w\ge0$, the remainder is bounded by
\[
\frac{\nu^N}{\pi N!}\int_0^\infty\rho^{\alpha N}e^{-\rho x\sin\delta}\dd\rho=O(x^{-\alpha N-1}).
\]
Applying~\eqref{eq:gammaint} with $z=ixe^{-i\delta}$ (whose real part $x\sin\delta$ is positive), the $n$-th term becomes
\[
\frac1\pi\Ree\Big[\frac{(-\nu)^ne^{-in\theta}}{n!}\,\Gamma(\alpha n+1)\,(ix)^{-\alpha n-1}\Big]
=\frac{(-\nu)^n\,\Gamma(\alpha n+1)}{\pi\,n!}\,\cos\Big(n\omega+\frac\pi2\Big)\,x^{-\alpha n-1} ,
\]
which equals $a_nx^{-\alpha n-1}$ for $n\ge1$ and vanishes for $n=0$. When $0<\alpha<1$, the same contour rotation applies; along the rotated ray, the sum of moduli of the power-series terms is bounded by $\exp(\nu\rho^\alpha-x\rho\sin\delta)$, which is integrable on $\oointerval{0}{\infty}$ for every $x>0$, justifying term-by-term integration of the full series.

(b) Because $\Ree(\nu e^{-i\theta})=1$, we have $|\varphi(t)|=e^{-t^\alpha}$ for $t>0$. Using $\big|e^{-itx}-\sum_{n<N}\frac{(-itx)^n}{n!}\big|\le\frac{(tx)^N}{N!}$ in~\eqref{eq:inversion} gives a remainder of size $O(x^N)$. Substituting $y=t^\alpha$ and invoking~\eqref{eq:gammaint}, we obtain
\[
\int_0^\infty t^n\varphi(t)\dd t=\frac1\alpha\,\Gamma\Big(\frac{n+1}\alpha\Big)\,\nu^{-(n+1)/\alpha}\,e^{i(n+1)\theta/\alpha} .
\]
The expression for $b_n$ then follows from $\Ree\big[(-i)^ne^{i(n+1)\theta/\alpha}\big]=\cos\big(\frac{(n+1)\theta}\alpha-\frac{n\pi}2\big)=\sin((n+1)\chi)$.
\end{proof}

By Section~\ref{subsec:gamma}, both $\Gamma(\alpha n+1)/n!$ (for $\alpha>1$) and $\Gamma(\frac{n+1}\alpha)/n!$ (for $\alpha<1$) grow faster than any geometric sequence. It only remains to verify that the sine factors do not suppress this growth.

\begin{proposition}\label{prop:twosided}
If $1<\alpha<2$, or if $0<\alpha<1$ and $0\le\beta<1$, then $f\notin\cD$.
\end{proposition}
\begin{proof}
Observe first that if $0<\omega<\pi$, then $|\sin(n\omega)|\ge\frac12\sin\omega$ for infinitely many integers $n$, because
\[
\sin\omega=\sin((n+1)\omega-n\omega)\le|\sin((n+1)\omega)|+|\sin(n\omega)| .
\]

Suppose first that $1<\alpha<2$. Then $\tan\frac{\pi\alpha}2<0$, so $\frac{\pi\alpha}2-\pi\le\theta\le0$ and hence $\omega=\frac{\pi\alpha}2+\theta$ lies in $[\pi\alpha-\pi,\frac{\pi\alpha}2]\subset\oointerval{0}{\pi}$. Consequently, $(a_n)$ does not grow at most geometrically. By Lemma~\ref{lem:exp}(a), the function $y\mapsto y^{1/\alpha}f(y^{1/\alpha})$ has the asymptotic expansion $\sum_{n\ge1}a_ny^{-n}$ at $\infty$, and therefore does not belong to $\cD$ by Lemma~\ref{lem:DMM}. Since $\cD$ contains real powers and is closed under products and composition, it follows that $f\notin\cD$.

Suppose next that $0<\alpha<1$ and $0\le\beta<1$. Then $0\le\theta<\frac{\pi\alpha}2$, whence $0<\chi\le\frac\pi2$. Applying the same trigonometric inequality with $\chi$ in place of $\omega$ shows that $(b_n)$ does not grow at most geometrically, and Lemma~\ref{lem:DMM} at $0^+$ yields $f\notin\cD$.
\end{proof}

\section{Stable densities on a half-line}\label{sec:onesided}

Consider now the one-sided regime $0<\alpha<1$ and $\beta=1$. Here $\theta=\frac{\pi\alpha}2$ and $\chi=0$, so every coefficient $b_n$ in Lemma~\ref{lem:exp}(b) vanishes. This vanishing reflects the geometry of the distribution: for $\beta=1$, the random variable is supported on $\cointerval{0}{\infty}$ and its density decays faster than any power of $x$ as $x\to0^+$, just as the L\'evy density $\frac1{\sqrt{2\pi}}x^{-3/2}e^{-1/(2x)}$ does.

\begin{proposition}\label{prop:onesided}
Let $0<\alpha<1$ and $\beta=1$. If $f\in\cD$, then $\alpha=\frac12$.
\end{proposition}

The remainder of this section establishes Proposition~\ref{prop:onesided} in four steps. First, a power change of variable isolates the leading exponential decay and leaves a factor admitting an asymptotic power series with coefficients $d_n$ (Step~1). Although the $d_n$ are not explicit, they govern the asymptotic expansion of the moments, which are explicit quotients of Gamma functions (Step~2). If $f\in\cD$, geometric growth of $(d_n)$ forces a certain Borel transform $\widehat\Lambda$ to be entire (Step~3). On the other hand, computing $\widehat\Lambda$ directly from Stirling's series reveals an uncanceled pole whenever $\alpha\ne\frac12$ (Step~4).

Let $X\sim S_\alpha(1)$. It is a classical fact that $X\ge0$ almost surely~\cite{Nolan2020}. By~\eqref{eq:cftheta}, $\EE[e^{itX}]=\exp(-\nu(-it)^\alpha)$ for $t>0$; since both sides are analytic for $\Imm t>0$ and continuous up to the real axis, evaluating at $t=is$ ($s>0$) yields $\EE[e^{-sX}]=e^{-\nu s^\alpha}$. Rescaling $X$ by a positive constant (which preserves membership of $f$ in $\cD$), we may assume that
\begin{equation}\label{eq:laplace}
\EE[e^{-sX}]=e^{-s^\alpha}\qquad(s\ge0).
\end{equation}
Set
\[
\gamma\defeq\frac1{1-\alpha}>1,\qquad V\defeq X^{-\alpha/(1-\alpha)},\qquad
A(u)\defeq\frac{(\sin\alpha u)^{\alpha/(1-\alpha)}\,\sin((1-\alpha)u)}{(\sin u)^{1/(1-\alpha)}}\quad(0<u<\pi).
\]
The exponent in $V$ is chosen so that the super-polynomial decay of $f(x)$ near $0^+$ transforms into the pure exponential factor $e^{-A(0)v}$ as $v\to\infty$. Suppose that $f\in\cD$. Then the density $g$ of $V$ also belongs to $\cD$, since it is obtained from $f$ by a power change of variable.

\medskip
\emph{Step 1: an asymptotic expansion for the density of $V$.} Ibragimov and Chernin~\cite{IbragimovChernin1959} and Zolotarev~\cite{Zolotarev1964} derived an integral representation for $f$; in Kanter's probabilistic formulation~\cite[Theorem~4.1]{Kanter1975}, $V$ has the same distribution as $T/A(U)$, where $T$ and $U$ are independent, $T$ is exponential with mean $1$, and $U$ is uniform on $\oointerval{0}{\pi}$. Conditionally on $U=u$, $T/A(u)$ has density $A(u)e^{-vA(u)}$, whence
\begin{equation}\label{eq:g}
g(v)=\frac1\pi\int_0^\pi A(u)\,e^{-vA(u)}\dd u\qquad(v>0).
\end{equation}
For large $v$, the integral is dominated by the minimum of $A$, which occurs at $u=0$. Indeed, $A$ extends to an even analytic function near $0$; from $\log\frac{\sin cu}{cu}=-\frac{c^2u^2}6+O(u^4)$, we obtain
\[
A(0)=(1-\alpha)\,\alpha^{\alpha/(1-\alpha)}>0,\qquad \log A(u)=\log A(0)+\frac\alpha2u^2+O(u^4).
\]
Moreover, $A$ is strictly increasing on $\oointerval{0}{\pi}$, because
\[
(1-\alpha)\frac{A'(u)}{A(u)}=\alpha\cdot\alpha\cot(\alpha u)+(1-\alpha)\cdot(1-\alpha)\cot((1-\alpha)u)-\cot u>0 .
\]
Indeed, for fixed $u\in\oointerval{0}{\pi}$ the map $\lambda\mapsto\lambda\cot(\lambda u)$ is strictly decreasing on $\ocinterval{0}{1}$, so both $\alpha\cot(\alpha u)$ and $(1-\alpha)\cot((1-\alpha)u)$ strictly exceed $\cot u$, and hence so does their convex combination with weights $\alpha$ and $1-\alpha$. Finally, $A(u)\to\infty$ as $u\to\pi$. We may therefore substitute $z\defeq A(u)-A(0)$ to write
\[
g(v)=\frac{e^{-A(0)v}}\pi\int_0^\infty e^{-vz}\,(A(0)+z)\,\frac{\mathrm du}{\mathrm dz}\dd z .
\]
For small $u$, $z=\frac{\alpha A(0)}2u^2+O(u^4)$ is an even analytic function of $u$, so $u$ equals $\sqrt z$ times a convergent power series in $z$, and $\frac{\mathrm du}{\mathrm dz}$ equals $z^{-1/2}$ times a convergent power series in $z$ with positive leading term. Applying Watson's lemma~\eqref{eq:watson} with $\lambda=\frac12$ yields real coefficients $d_n$, with $d_0>0$, such that
\begin{equation}\label{eq:gexp}
e^{A(0)v}\,v^{1/2}\,g(v)\sim\sum_{n\ge0}d_n\,v^{-n}\qquad(v\to\infty).
\end{equation}
Since the left-hand side belongs to $\cD$, Lemma~\ref{lem:DMM} produces a constant $C$ such that
\begin{equation}\label{eq:geo}
|d_n|\le C^n\qquad(n\ge1).
\end{equation}

\medskip
\emph{Step 2: the moments of $V$.} Multiplying~\eqref{eq:laplace} by $s^{a-1}$ ($a>0$) and integrating over $\oointerval{0}{\infty}$, we obtain from~\eqref{eq:gammaint} that $\Gamma(a)\,\EE[X^{-a}]=\int_0^\infty s^{a-1}e^{-s^\alpha}\dd s=\frac1\alpha\Gamma(\frac a\alpha)$, and hence
\[
\EE[X^{-a}]=\frac{\Gamma(1+\frac a\alpha)}{\Gamma(1+a)} .
\]
For $p>0$, set $a\defeq\frac{\alpha p}{1-\alpha}=(\gamma-1)p$, so that $\frac a\alpha=\gamma p$ and $\EE[V^p]=\Gamma(1+\gamma p)/\Gamma(1+(\gamma-1)p)$. Comparing $\EE[V^p]$ against the moment $\int_0^\infty v^p\,e^{-A(0)v}v^{-1/2}\dd v=\Gamma(p+\frac12)A(0)^{-p-1/2}$ of the leading term in~\eqref{eq:gexp}, we define
\begin{equation}\label{eq:Rdef}
R(p)\defeq\frac{A(0)^{p+1/2}}{\Gamma(p+\frac12)}\,\EE[V^p]=\frac{A(0)^{p+1/2}\,\Gamma(1+\gamma p)}{\Gamma(1+(\gamma-1)p)\,\Gamma(p+\frac12)} .
\end{equation}
Splitting $\EE[V^p]=\int_0^\infty v^pg(v)\dd v$ at a large threshold $v_0$, the contribution of $\oointerval{0}{v_0}$ is at most $v_0^p$, which is super-exponentially negligible compared with $\Gamma(p+\frac12)A(0)^{-p-1/2}$. Substituting~\eqref{eq:gexp} on $\oointerval{v_0}{\infty}$ therefore gives, for every $N\ge1$ as $p\to\infty$,
\begin{equation}\label{eq:R}
R(p)=\sum_{n<N}\frac{d_n\,A(0)^n}{(p-\frac12)(p-\frac32)\cdots(p-n+\frac12)}+O(p^{-N}).
\end{equation}
In particular, $R(p)\to d_0$ as $p\to\infty$.

\medskip
\emph{Step 3: an entire Borel transform.} Expanding each rational term in~\eqref{eq:R} in powers of $p^{-1}$, let $1+Q$ denote the resulting formal asymptotic series of $R(p)/d_0$ in $p^{-1}$, where $Q$ has no constant term. To compute $\widehat Q$, observe that for $n\ge1$ and $p>n-\frac12$, the substitution $y=e^{-\tau}$ together with the Beta integral $\int_0^1y^{a-1}(1-y)^{n-1}\dd y=\Gamma(a)\Gamma(n)/\Gamma(a+n)$ yields
\[
\int_0^\infty e^{-p\tau}\,e^{\tau/2}\,\frac{(e^\tau-1)^{n-1}}{(n-1)!}\dd\tau=\frac1{(p-\frac12)(p-\frac32)\cdots(p-n+\frac12)} .
\]
By Watson's lemma, the Borel transform of the right-hand side is the Taylor series of $e^{\tau/2}(e^\tau-1)^{n-1}/(n-1)!$ at $0$, so
\[
\widehat Q(\tau)=\sum_{n\ge1}\frac{d_n\,A(0)^n}{d_0}\,e^{\tau/2}\,\frac{(e^\tau-1)^{n-1}}{(n-1)!} .
\]
This identity holds in the ring of formal power series, since only terms with $n\le j+1$ contribute to the coefficient of $\tau^j$. By the geometric bound~\eqref{eq:geo}, the series converges uniformly on every compact subset of $\C$, so $\widehat Q$ defines an entire function.

The function $R$ in~\eqref{eq:Rdef} is a quotient of Gamma functions. Its logarithm is a sum of four functions, each with a known expansion whose Borel transform has visible poles. We therefore pass to the logarithm. If all the poles cancel, the Borel transform is entire. We show that this happens only for $\alpha=\frac12$. For $\alpha=\frac12$, one has $A(u)=\frac1{4\cos^2(u/2)}$, the density of $V$ is proportional to $v^{-1/2}e^{-v/4}$, and $R$ is constant.

Consider the formal series $\Lambda\defeq\log(1+Q)=\sum_{n\ge1}\frac{(-1)^{n-1}}nQ^n$ in $p^{-1}$. By the convolution rule for products, $\widehat\Lambda=\sum_{n\ge1}\frac{(-1)^{n-1}}n\,\widehat Q^{*n}$, where $\widehat Q^{*n}$ denotes the $n$-fold convolution of $\widehat Q$ with itself. If $|\widehat Q(\tau)|\le M$ on the disc $|\tau|\le\tau_0$, induction on $n$ gives
\[
|\widehat Q^{*n}(\tau)|\le M^n\,\frac{|\tau|^{n-1}}{(n-1)!}\qquad(|\tau|\le\tau_0).
\]
Hence this series also converges uniformly on every disc, proving that $\widehat\Lambda$ is entire.

\medskip
\emph{Step 4: existence of a pole when $\alpha\ne\frac12$.} Combining~\eqref{eq:loggamma} with the duplication formula yields
\[
\log\Gamma\big(z+\tfrac12\big)\sim z\log z-z+\tfrac12\log(2\pi)+\St(2z)-\St(z).
\]
Taking logarithms in~\eqref{eq:Rdef} and inserting these expansions produces $\Lambda$ up to a linear combination of $p\log p$, $p$, $\log p$, and a constant. Because $\log(R(p)/d_0)\to0$ as $p\to\infty$, all non-decaying terms must cancel identically, leaving
\begin{equation}\label{eq:LambdaJ}
\Lambda=\St(\gamma p)-\St((\gamma-1)p)-\St(2p)+\St(p) .
\end{equation}
By~\eqref{eq:stirling} and the generating function of the Bernoulli numbers, the Borel transform of $\St(p)$ is
\[
h(\tau)\defeq\sum_{n\ge1}\frac{B_{2n}}{2n(2n-1)}\,\frac{\tau^{2n-2}}{(2n-2)!}=\sum_{n\ge1}\frac{B_{2n}}{(2n)!}\,\tau^{2n-2}=\frac1{\tau^2}\Big(\frac\tau{e^\tau-1}-1+\frac\tau2\Big).
\]
This function is meromorphic on $\C$ with simple poles at $2\pi ik$, $k\in\Z\setminus\{0\}$. For any $\lambda>0$, the Borel transform of $\St(\lambda p)$ is $\frac1\lambda h(\frac\tau\lambda)$, which has simple poles at $2\pi ik\lambda$. From~\eqref{eq:LambdaJ} we therefore obtain
\begin{equation}\label{eq:Lambda}
\widehat\Lambda(\tau)=\frac1\gamma\,h\Big(\frac\tau\gamma\Big)-\frac1{\gamma-1}\,h\Big(\frac\tau{\gamma-1}\Big)-\frac12\,h\Big(\frac\tau2\Big)+h(\tau) .
\end{equation}
The poles of these four terms nearest to the origin lie at distances $2\pi\gamma$, $2\pi(\gamma-1)$, $4\pi$, and $2\pi$, respectively. Recall that $\gamma>1$:
\begin{itemize}
\item if $1<\gamma<2$, the strictly smallest modulus is $2\pi(\gamma-1)$, attained uniquely by the second term, so its pole at $2\pi i(\gamma-1)$ cannot be canceled;
\item if $\gamma>2$, the strictly smallest modulus is $2\pi$, attained uniquely by the fourth term, so its pole at $2\pi i$ cannot be canceled.
\end{itemize}
In either case $\widehat\Lambda$ possesses a pole, contradicting its entirety from Step~3. Consequently $\gamma=2$, that is $\alpha=\frac12$, which completes the proof of Proposition~\ref{prop:onesided}. \qed

\smallskip
\begin{remark}
When $\gamma=2$, the four terms in~\eqref{eq:Lambda} cancel identically, reflecting the duplication formula for $\Gamma$ and corresponding to the L\'evy distribution.
\end{remark}

\section{Stable densities of index one}\label{sec:one}

The case $\alpha=1$ with $\beta\ne0$ requires a different argument. Whereas for $\beta=0$ the characteristic function reduces to $e^{-|t|}$ and yields the explicit Cauchy density $\frac1{\pi(1+x^2)}\in\cD$, nonzero skewness introduces the logarithmic phase factor $\exp(-i\kappa t\log|t|)$ in~\eqref{eq:cf}, where $\kappa\defeq2\beta/\pi$. This logarithmic term alters the tail asymptotics: instead of a pure power series in $x^{-\alpha}$ at $\infty$, the expansion of $f(x)$ contains mixed logarithmic terms $x^{-n}(\log x)^j$ because the phase $|t|\log|t|$ shifts the tail slowly by $\kappa\log x$. The logarithmic translation $x\mapsto x+\kappa\log x$ belongs to $\cD$, so if $f\in\cD$ then the shifted function $\tilde f(x)\defeq f(x+\kappa\log x)$ also belongs to $\cD$ for large $x$. As we show below, this shift removes all $\log x$ factors and restores a pure asymptotic power series $x\tilde f(x)\sim\sum_{n\ge0}c_n x^{-n}$ at $\infty$. Unlike the explicit coefficients of Section~\ref{sec:twosided}, the new coefficients $c_n$ are oscillatory integrals involving powers of $\log\xi$ whose growth is difficult to bound directly; instead, we obtain an exact identity that relates all the $c_n$ through Hankel's contour integral, and we prove that it is incompatible with geometric growth.

\begin{proposition}\label{prop:one}
If $\alpha=1$ and $0<\beta\le1$, then $f\notin\cD$.
\end{proposition}

The proof proceeds in four steps: rotating the Fourier integral onto the imaginary axis (Step~1), eliminating the logarithms via the shift $x\mapsto x+\kappa\log x$ (Step~2), establishing a formal identity relating all coefficients $c_n$ (Step~3), and deriving a contradiction from the growth of an entire function (Step~4).

\medskip
\emph{Step 1: a real integral representation.} We first show that for every $x\in\R$,
\begin{equation}\label{eq:rep}
f(x)=\frac1\pi\int_0^\infty e^{-x\tau-\kappa\tau\log\tau}\,\sin((1+\beta)\tau)\dd\tau .
\end{equation}
To prove~\eqref{eq:rep}, we rotate the half-line in~\eqref{eq:inversion} by the angle $\delta=\frac\pi2$. Writing $t=|t|e^{-i\psi}$ with $0\le\psi\le\frac\pi2$, the real part of $-itx-t-i\kappa t\log t$ equals
\[
-|t|\big((x+\kappa\log|t|)\sin\psi+(1+\kappa\psi)\cos\psi\big).
\]
Whenever $x+\kappa\log|t|\ge1$, this quantity is at most $-|t|$ because $\kappa\psi\ge0$ and $\sin\psi+\cos\psi\ge1$. On the remaining compact region $|t|<e^{(1-x)/\kappa}$, the integrand is bounded uniformly in $\psi$ because $t\log t\to0$ as $t\to0$. Lemma~\ref{lem:rotation} therefore applies with $a=c=1$ and a constant $C$ depending on $x$. Along the rotated half-line $t=-i\tau$ ($\tau>0$), we have $\log t=\log\tau-\frac{i\pi}2$ and $\frac{\kappa\pi}2=\beta$, so the exponent becomes $-x\tau-\kappa\tau\log\tau+i(1+\beta)\tau$. Taking the real part using $\Ree\big(-ie^{i(1+\beta)\tau}\big)=\sin((1+\beta)\tau)$ gives~\eqref{eq:rep}.

\medskip
\emph{Step 2: removing the logarithms.} Assume toward a contradiction that $f\in\cD$. Then $\tilde f(x)\defeq f(x+\kappa\log x)$ belongs to $\cD$ for large $x$. Replacing $x$ by $x+\kappa\log x$ in~\eqref{eq:rep} and substituting $\tau=\xi/x$, the exponent simplifies to
\[
-\xi-\frac{\kappa\xi}x\log x-\frac{\kappa\xi}x(\log\xi-\log x)=-\xi-\frac{\kappa\xi}x\log\xi .
\]
All occurrences of $\log x$ have canceled; writing $\eta\defeq1/x$, we obtain
\[
x\tilde f(x)=\frac1\pi\int_0^\infty e^{-\xi}\,e^{-\kappa\eta\xi\log\xi}\,\sin((1+\beta)\eta\xi)\dd\xi
=\frac1\pi\Imm\int_0^\infty e^{-\xi}\,e^{\eta\xi(i(1+\beta)-\kappa\log\xi)}\dd\xi .
\]
We expand the second exponential in powers of $\eta$. For $0\le\eta\le1$, its $N$-th derivative with respect to $\eta$ is bounded in modulus by $e^{\kappa/e}\,\xi^N(1+\beta+\kappa|\log\xi|)^N$, since $-\xi\log\xi\le\frac1e$ on $\oointerval{0}{\infty}$. As this majorant is integrable against $e^{-\xi}$, Taylor's formula yields the asymptotic expansion
\begin{equation}\label{eq:cn}
x\tilde f(x)\sim\sum_{n\ge0}c_n\,x^{-n},\qquad
c_n\defeq\frac1{\pi\,n!}\Imm\int_0^\infty e^{-\xi}\,\xi^n\,\big(i(1+\beta)-\kappa\log\xi\big)^n\dd\xi .
\end{equation}
By Lemma~\ref{lem:DMM}, there exists a constant $C$ such that $|c_n|\le C^n$ for all $n\ge1$. Notice also that $c_0=0$.

\needspace{8\baselineskip}
\medskip
\emph{Step 3: an identity among the coefficients.}
\begin{lemma}\label{lem:id}
As formal power series in $\tau$,
\begin{equation}\label{eq:id}
\sum_{n\ge0}\frac{(n+1)\,c_n\,\tau^n}{\Gamma(n+2-\kappa\tau)}=\frac{\sin((1+\beta)\tau)}\pi .
\end{equation}
\end{lemma}
Here each factor $1/\Gamma(n+2-\kappa\tau)$ is expanded in its Taylor series in $\tau$, so only finitely many terms contribute to any given power of $\tau$.

The identity comes from the following formal computation, which is not used in the proof. By~\eqref{eq:rep}, $f$ is the Laplace transform of $\tau^{-\kappa\tau}\sin((1+\beta)\tau)/\pi$. We invert this transform, substitute $y=x+\kappa\log x$ and $f(y)=\sum_nc_nx^{-n-1}$, and use $dy=(1+\kappa/x)\,dx$. Hankel's formula for $1/\Gamma$ turns the $n$-th term into
\[
c_n\tau^{n-\kappa\tau}\Big(\frac1{\Gamma(n+1-\kappa\tau)}+\frac{\kappa\tau}{\Gamma(n+2-\kappa\tau)}\Big)=\frac{(n+1)\,c_n\,\tau^{n-\kappa\tau}}{\Gamma(n+2-\kappa\tau)} ,
\]
and division by $\tau^{-\kappa\tau}$ gives~\eqref{eq:id}.

\begin{proof}
\emph{Reduction to monomials.} Let $\Gamma^{(k)}$ denote the $k$-th derivative of $\Gamma$, so that $\Gamma^{(k)}(a)=\int_0^\infty e^{-\xi}\xi^{a-1}(\log\xi)^k\dd\xi$ for $\Ree a>0$. For any formal power series $L(\tau)=\sum_{j\ge0}\ell_j\tau^j$, define $c_n(L)$ to be the coefficient of $\eta^n$ in $\int_0^\infty e^{-\xi}e^{-\kappa\eta\xi\log\xi}L(\eta\xi)\dd\xi$, namely
\[
c_n(L)\defeq\sum_{j=0}^n\ell_j\,\frac{(-\kappa)^{n-j}}{(n-j)!}\,\Gamma^{(n-j)}(n+1) .
\]
By~\eqref{eq:cn}, $c_n=c_n(L)$ for $L(\tau)=\frac1\pi\sin((1+\beta)\tau)$. We prove that for every formal series $L$,
\[
\sum_{n\ge0}\frac{(n+1)\,c_n(L)\,\tau^n}{\Gamma(n+2-\kappa\tau)}=L(\tau) .
\]
By linearity in $L$, it suffices to check this for $L(\tau)=\tau^{m-1}$ with an integer $m\ge1$. Then $c_n(L)=0$ for $n<m-1$. Setting $n=m-1+k$ ($k\ge0$) and $q\defeq-\kappa\tau$, the desired identity reduces to
\begin{equation}\label{eq:idm}
\sum_{k\ge0}\frac{q^k}{k!}\,\Gamma^{(k)}(m+k)\,\frac{m+k}{\Gamma(m+k+1+q)}=1
\end{equation}
as formal power series in $q$.

\emph{Representation on the Hankel contour.} Applying $\Gamma(a+1)=a\Gamma(a)$ with $a=m+k+q$ gives
\[
\frac{m+k}{\Gamma(m+k+1+q)}=\frac1{\Gamma(m+k+q)}-\frac q{\Gamma(m+k+1+q)} .
\]
By Hankel's formula~\eqref{eq:hankel}, the left-hand side of~\eqref{eq:idm} equals
\begin{equation}\label{eq:hankelsum}
\frac1{2\pi i}\int_\cH e^\zeta\,\zeta^{-q}\,\Big(1-\frac q\zeta\Big)\sum_{k\ge0}\frac{q^k}{k!}\,\Gamma^{(k)}(m+k)\,\zeta^{-m-k}\dd\zeta .
\end{equation}

\emph{Change of variable.} Set $\zeta_q\defeq\zeta-q\log\zeta$, so that $e^\zeta\zeta^{-q}=e^{\zeta_q}$ and $1-\frac q\zeta=\frac{\partial\zeta_q}{\partial\zeta}$. The inner sum in~\eqref{eq:hankelsum} also depends on $\zeta$ solely through $\zeta_q$. Indeed, for $\zeta>0$, substituting $\xi=\zeta y$ yields
\[
\sum_{k\ge0}\frac{q^k}{k!}\,\Gamma^{(k)}(m+k)\,\zeta^{-m-k}
=\int_0^\infty e^{-\zeta y+qy\log(\zeta y)}\,y^{m-1}\dd y
=\int_0^\infty e^{-\zeta_qy+qy\log y}\,y^{m-1}\dd y .
\]
Expanding $e^{qy\log y}$ gives $\sum_{k\ge0}q^kK_k(\zeta_q)$, where by~\eqref{eq:gammaint},
\begin{equation}\label{eq:K}
K_k(z)\defeq\frac1{k!}\int_0^\infty e^{-zy}\,y^{m+k-1}(\log y)^k\dd y=\frac1{k!}\,\frac{\partial^k}{\partial a^k}\big[\Gamma(a)\,z^{-a}\big]_{a=m+k} .
\end{equation}
Each equality holds coefficientwise in $q$. At every order in $q$, both sides are analytic in $\zeta\in\C\setminus\ocinterval{-\infty}{0}$, so they agree throughout the slit plane and in particular on $\cH$. Hence~\eqref{eq:hankelsum} becomes
\begin{equation}\label{eq:hankelq}
\sum_{k\ge0}q^k\,\frac1{2\pi i}\int_\cH e^{\zeta_q}\,K_k(\zeta_q)\,\frac{\partial\zeta_q}{\partial\zeta}\dd\zeta .
\end{equation}

\emph{Independence from $q$.} We wish to change the integration variable from $\zeta$ to $\zeta_q$. At the level of formal series in $q$, observe that for any analytic function $\Psi$,
\[
\frac\partial{\partial q}\Big[\Psi(\zeta_q)\,\frac{\partial\zeta_q}{\partial\zeta}\Big]=\frac\partial{\partial\zeta}\Big[\Psi(\zeta_q)\,\frac{\partial\zeta_q}{\partial q}\Big],
\]
since both sides equal $\Psi'(\zeta_q)\frac{\partial\zeta_q}{\partial q}\frac{\partial\zeta_q}{\partial\zeta}+\Psi(\zeta_q)\frac{\partial^2\zeta_q}{\partial q\,\partial\zeta}$. Taking $\Psi(z)=e^zK_k(z)$, we see that in each integral of~\eqref{eq:hankelq}, the coefficient of every positive power of $q$ is the contour integral along $\cH$ of the $\zeta$-derivative of a function that vanishes along both unbounded ends of $\cH$ because of the factor $e^\zeta$. Every positive-power coefficient therefore vanishes, allowing us to replace $\zeta_q$ by $\zeta$.

\emph{Evaluation.} By~\eqref{eq:K} and Hankel's formula~\eqref{eq:hankel}, the left-hand side of~\eqref{eq:idm} reduces to
\[
\sum_{k\ge0}\frac{q^k}{k!}\,\frac{\partial^k}{\partial a^k}\Big[\Gamma(a)\,\frac1{2\pi i}\int_\cH e^\zeta\,\zeta^{-a}\dd\zeta\Big]_{a=m+k}
=\sum_{k\ge0}\frac{q^k}{k!}\,\frac{\partial^k}{\partial a^k}\big[1\big]_{a=m+k}=1 ,
\]
as only the $k=0$ term survives.
\end{proof}

\medskip
\emph{Step 4: the contradiction.} By Stirling's formula, for $|\tau|\le\tau_0$ and all sufficiently large $n$ we have $|1/\Gamma(n+2-\kappa\tau)|\le n^{\kappa\tau_0}/n!$. Since $|c_n|\le C^n$ for $n\ge1$ and $c_0=0$, the left-hand side of~\eqref{eq:id} converges uniformly on every compact subset of $\C$, defining an entire function of $\tau$. By Lemma~\ref{lem:id}, this entire function shares the same Taylor series at $0$ as $\frac1\pi\sin((1+\beta)\tau)$, so the two functions coincide everywhere on $\C$. Evaluating at $-\tau$ with $\tau>0$ and using $\Gamma(a+n)=a(a+1)\cdots(a+n-1)\,\Gamma(a)\ge n!\,\Gamma(a)$ for $a\ge1$, we obtain
\[
\frac{|\sin((1+\beta)\tau)|}\pi\le\sum_{n\ge0}\frac{(n+1)(C\tau)^n}{\Gamma(n+2+\kappa\tau)}\le\frac1{\Gamma(2+\kappa\tau)}\sum_{n\ge0}\frac{(n+1)(C\tau)^n}{n!}=\frac{(1+C\tau)\,e^{C\tau}}{\Gamma(2+\kappa\tau)} .
\]
Because $\kappa>0$, $\Gamma(2+\kappa\tau)$ grows faster than any exponential in $\tau$, so the right-hand side tends to $0$ as $\tau\to\infty$. Meanwhile the left-hand side oscillates with positive amplitude $1/\pi$, a contradiction. This proves Proposition~\ref{prop:one}. \qed

\smallskip
\begin{remark}
The assumption $\kappa>0$ (that is, $\beta\ne0$) is used in the final estimate: when $\beta=0$, the denominators reduce to $\Gamma(n+2)$, independent of $\tau$, consistent with the Cauchy density belonging to $\cD$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By the reductions of Section~\ref{subsec:density}, it suffices to consider $S_\alpha(\beta)$ with $0\le\beta\le1$. The Gaussian, Cauchy, and L\'evy densities belong to $\cD$, whereas all remaining cases are excluded by Propositions~\ref{prop:twosided}, \ref{prop:onesided}, and~\ref{prop:one}.
\end{proof}

\section{Distribution functions and quantile functions}\label{sec:cdf}

Because $\cD$ is closed under differentiation and under inversion of strictly monotone functions (Section~\ref{subsec:omin}), the distribution function $G$ and the quantile function $G^{-1}$ either both belong to $\cD$ or neither does, and membership of $G$ in $\cD$ forces the density $G'$ to lie in $\cD$. By Theorem~\ref{thm:A}, it remains to consider the three explicit distributions in Corollary~\ref{cor:cdf}. Integration, however, does not preserve $\cD$: while the Cauchy density integrates to an $\arctan$ function in $\cD$, the Gaussian distribution function $\Phi$ falls outside $\cD$ by van den Dries, Macintyre, and Marker~\cite[Theorem~5.11]{DMM1997}, and the reflection-principle relation between the L\'evy and Gaussian distribution functions eliminates the L\'evy case as well.

\begin{proof}[Proof of Corollary~\ref{cor:cdf}]
Let $G$ be the distribution function of a stable distribution. Then $G$ is continuous and strictly increasing on the interior of the support, where the quantile function $G^{-1}$ is its inverse. Since $\cD$ is closed under inversion, $G\in\cD$ if and only if $G^{-1}\in\cD$. Moreover, closure under differentiation implies that if $G\in\cD$, then the density $G'$ belongs to $\cD$. By Theorem~\ref{thm:A}, only three families remain.

In the Cauchy case, $G(x)=\frac12+\frac1\pi\arctan x$ belongs to $\cD$.

In the Gaussian case, we must show that $\Phi\notin\cD$, a theorem of van den Dries, Macintyre, and Marker~\cite[Theorem~5.11]{DMM1997} that follows directly from Lemma~\ref{lem:DMM}. Substituting $u=x+\frac wx$ gives
\[
\sqrt{2\pi}\,x\,e^{x^2/2}\,(1-\Phi(x))=x\int_x^\infty e^{(x^2-u^2)/2}\dd u=\int_0^\infty e^{-w}\,e^{-w^2/(2x^2)}\dd w\sim\sum_{n\ge0}\frac{(-1)^n(2n)!}{2^n\,n!}\,x^{-2n}
\]
as $x\to\infty$. Since $(2n)!/(2^n n!)=(2n-1)!!$ grows faster than any geometric sequence, Lemma~\ref{lem:DMM} shows that the left-hand side is not in $\cD$, whence $\Phi\notin\cD$.

Finally, in the L\'evy case, Section~\ref{subsec:stable} gives $G(x)=2(1-\Phi(x^{-1/2}))$ for $x>0$. If $G$ were in $\cD$, then $\Phi$ would belong to $\cD$ on $\oointerval{0}{\infty}$, contradicting the Gaussian case just established.
\end{proof}

\section{Linear differential equations for stable distributions}\label{sec:dfinite}

We now turn from $\Ran$-definability to differential finiteness (Theorem~\ref{thm:dfinite}). On the spatial side, a stable density $f$ is typically known only through its Fourier inversion integral, making it unobvious whether $f$ satisfies a polynomial-coefficient linear differential equation. Passing to the Fourier transform converts the problem into an explicit one: on tempered distributions, Fourier transformation induces an isomorphism of the algebra of polynomial-coefficient differential operators, sending multiplication by $x$ to $-i\,\mathrm{d}/\mathrm{d}t$ and differentiation $\mathrm{d}/\mathrm{d}x$ to multiplication by $-it$. Thus $f$ is D-finite on $\R$ if and only if its characteristic function $\varphi(t)$ satisfies a nonzero polynomial-coefficient linear differential equation on $\R$ in the sense of distributions (and hence pointwise on each open half-axis). The distinction matters at $t=0$, where $\varphi$ is not differentiable for $\alpha\le1$.

The necessity part of Theorem~\ref{thm:dfinite} also follows from that of Theorem~\ref{thm:ade}, since a linear equation is algebraic. The proof below is more elementary.

This Fourier-side viewpoint makes the criterion $\alpha\in\Q$ and $(\alpha\ne1\text{ or }\beta=0)$ transparent. Away from the finitely many zeros of its leading coefficient, any polynomial-coefficient linear differential equation of order $d$ has a $d$-dimensional local solution space invariant under analytic continuation around $t=0$. Examining~\eqref{eq:cf} on $t>0$, continuation around the origin multiplies $t^\alpha$ by $e^{2\pi i\alpha}$ when $\alpha\ne1$, and the functions obtained after $k=0,1,2,\dots$ turns span a finite-dimensional space only if $\alpha\in\Q$; when $\alpha=1$, the logarithmic branch point $t\log t$ produces infinitely many linearly independent exponential multipliers unless $\beta=0$. Conversely, whenever $\alpha\in\Q$ and $(\alpha\ne1\text{ or }\beta=0)$, the logarithmic derivative $\varphi'/\varphi$ is algebraic over $\C(t)$ on each half-axis, yielding an annihilating operator off the origin whose distributional defect at $\{0\}$ can be removed by multiplying on the left by a power of $t$.

\begin{example}\label{ex:odes}
The three explicit densities of Section~\ref{subsec:stable} satisfy first-order linear differential equations with polynomial coefficients on $\R$, whose Fourier transforms illustrate the mechanism of Theorem~\ref{thm:dfinite}:
\begin{itemize}
\item \emph{Gaussian} \textup{(}$f(x)=\frac1{\sqrt{2\pi}}e^{-x^2/2}$\textup{)}:
\[
f'(x)+xf(x)=0\qquad(x\in\R),
\]
whose Fourier transform is $\varphi'(t)+t\varphi(t)=0$ for $\varphi(t)=e^{-t^2/2}$.
\item \emph{Cauchy} \textup{(}$f(x)=\frac1{\pi(1+x^2)}$\textup{)}:
\[
(1+x^2)f'(x)+2xf(x)=0\qquad(x\in\R).
\]
Under Fourier transformation, this becomes $it(\varphi''(t)-\varphi(t))=0$ for $\varphi(t)=e^{-|t|}$: off the origin $\varphi''-\varphi=0$, while in tempered distributions $\varphi''-\varphi=-2\delta_0$, and multiplication by $t$ annihilates the Dirac mass at $0$.
\item \emph{L\'evy} \textup{(}$f(x)=\frac1{\sqrt{2\pi}}x^{-3/2}e^{-1/(2x)}$ for $x>0$, and $f(x)=0$ for $x\le0$\textup{)}:
\[
2x^2f'(x)+(3x-1)f(x)=0\qquad(x\in\R),
\]
which holds pointwise on the whole line with a singular point at $x=0$. Its Fourier transform is $2it\varphi''(t)+i\varphi'(t)-\varphi(t)=0$ for $\varphi(t)=\exp(-\sqrt{-2it})$, whose leading coefficient $2it$ vanishes at the square-root branch point $t=0$.
\end{itemize}
By contrast, for an irrational index such as $\alpha=\sqrt2$ with $\beta=0$, the characteristic function on $t>0$ is $\varphi(t)=\exp(-t^{\sqrt2})$. Analytic continuation $k$ times counterclockwise around $t=0$ yields $\exp(-e^{2\pi ik\sqrt2}t^{\sqrt2})$ ($k\in\Z$). Because the factors $e^{2\pi ik\sqrt2}$ are pairwise distinct, these functions span an infinite-dimensional space, so $\varphi$ cannot satisfy any polynomial-coefficient linear differential equation on $\oointerval{0}{\infty}$ and the density is not D-finite on $\R$ (or on any nonempty open interval). On the other hand, at rational indices outside the three classical distributions, such as $\alpha=\frac32$, $\beta=0$, the density lies outside $\cD$ by Theorem~\ref{thm:A}, yet is D-finite on $\R$ by Theorem~\ref{thm:dfinite}.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:dfinite}]
We work in the normalization~\eqref{eq:cf}, which entails no loss of generality because affine changes of variable preserve the existence of a polynomial-coefficient linear differential equation.

\emph{Fourier transformation.} Let $\mathcal F$ denote the Fourier transform with the sign convention of~\eqref{eq:cf}, namely $\mathcal F(f)=\varphi$. Acting on tempered distributions, $\mathcal F$ sends multiplication by $x$ to $-i\,\mathrm{d}/\mathrm{d}t$ and differentiation $\mathrm{d}/\mathrm{d}x$ to multiplication by $-it$. These rules define an isomorphism between the algebras of polynomial-coefficient differential operators in $x$ and in $t$, with inverse given by $\mathcal F^{-1}$. In particular, any nonzero operator annihilating $f$ transforms into a nonzero operator annihilating $\varphi$ on $\R$, and hence on each open half-axis.

\emph{Necessity for $\alpha\ne1$.} On $t>0$, we have $\varphi(t)=\exp(-ct^\alpha)$ with $c\defeq1-i\beta\tan(\pi\alpha/2)\ne0$. Suppose that $\varphi$ satisfies a polynomial-coefficient equation of order $d$ on $\oointerval{0}{\infty}$. Choose a positive base point $t_0$ smaller than the modulus of every nonzero root of the leading coefficient, so that the circle $|t|=t_0$ avoids all zeros of that coefficient. All analytic germs obtained by continuing $\varphi$ around this circle belong to the same $d$-dimensional local solution space at $t_0$. After $k$ counterclockwise turns, the continued germ is $\exp(-ce^{2\pi ik\alpha}t^\alpha)$. If $\alpha$ is irrational, the coefficients $\lambda_k\defeq-ce^{2\pi ik\alpha}$ ($k=0,1,\dots,d$) are pairwise distinct. Passing to the local biholomorphic coordinate $w=t^\alpha$ near $t_0$, the $d+1$ germs $e^{\lambda_k w}$ have a nonvanishing Wronskian (reducing to a Vandermonde determinant in the $\lambda_k$) and are therefore linearly independent—a contradiction in a $d$-dimensional solution space.

\emph{Necessity for $\alpha=1$.} On $t>0$, the characteristic function takes the form $\varphi(t)=\exp(-t+bt\log t)$ with $b\defeq-2i\beta/\pi$. After $k$ counterclockwise turns around $|t|=t_0$, the germ is multiplied by $\exp(2\pi ikbt)$. When $\beta\ne0$, the exponents $2\pi ikb$ ($k=0,1,\dots,d$) are pairwise distinct, so the multipliers $\exp(2\pi ikbt)$ are linearly independent by the same Vandermonde argument. Multiplication by the nonvanishing germ $\varphi$ preserves linear independence, again contradicting finite-dimensionality of the solution space.

\emph{Local equations.} When $\alpha\ge1$, Proposition~\ref{prop:local} ensures that $f$ is real-analytic on $\R$, so any polynomial-coefficient equation holding on a nonempty open interval extends to $\R$ by analytic continuation. When $\alpha<1$, consider the positive half-axis in the normalization~\eqref{eq:cf}. By Lemma~\ref{lem:exp}(a), the series $f(x)=x^{-1}\sum_{n\ge1}a_nx^{-n\alpha}$ converges for every $x>0$; moreover, since $\Gamma(\alpha n+1)/n!$ decays super-exponentially for $\alpha<1$, the series $h(z)\defeq\sum_{n\ge1}a_nz^n$ is entire. If $\oointerval{0}{\infty}$ lies in the support (i.e., $\beta>-1$), then the angle $\omega=\frac{\pi\alpha}2+\theta$ in Lemma~\ref{lem:exp} satisfies $0<\omega<\pi$, so infinitely many coefficients $a_n$ are nonzero by the sine inequality in Proposition~\ref{prop:twosided}. Suppose $\alpha$ is irrational and $f$ satisfies a polynomial-coefficient equation on an open subinterval of $\oointerval{0}{\infty}$. By Proposition~\ref{prop:local}, the equation extends to all of $\oointerval{0}{\infty}$. Continuing $f(x)=x^{-1}h(x^{-\alpha})$ around a large circle $|x|=R$ enclosing all zeros of the leading coefficient, a nontrivial linear dependence among finitely many continued germs yields
\[
\sum_{n\ge1}a_n\,P(e^{-2\pi in\alpha})\,z^n=0,\qquad z=x^{-\alpha},
\]
for a nonzero polynomial $P$, holding near $z=R^{-\alpha}$ and hence identically for the entire series in $z$. Thus $a_nP(e^{-2\pi in\alpha})=0$ for every $n\ge1$. Since $P$ has only finitely many roots whereas the points $e^{-2\pi in\alpha}$ are pairwise distinct for irrational $\alpha$, this contradicts the infinitude of nonzero $a_n$. The negative half-axis follows by reflection ($X\mapsto-X$). If instead $G$ satisfies a local equation on an open interval, the derivative argument below yields a local equation for $f$ on the same interval.

\emph{Sufficiency.} Write $\alpha=a/b$ with positive integers $a,b$. When $\alpha\ne1$, \eqref{eq:cf} shows that the logarithmic derivative $\varphi'/\varphi$ lies in $K_+\defeq\C(t^{1/b})$ on $\oointerval{0}{\infty}$ and in $K_-\defeq\C((-t)^{1/b})$ on $\oointerval{-\infty}{0}$; the same holds trivially when $\alpha=1$ and $\beta=0$. Both field extensions have degree at most $b$ over $\C(t)$ and are closed under differentiation $\mathrm{d}/\mathrm{d}t$. By induction on $j\ge0$, the ratios $r_j^\pm\defeq\varphi^{(j)}/\varphi$ belong to $K_\pm$ on the respective half-axes. Since $K_+\oplus K_-$ has dimension at most $2b$ over $\C(t)$, the $2b+1$ pairs $(r_j^+,r_j^-)$ ($0\le j\le 2b$) are linearly dependent over $\C(t)$. Clearing denominators yields a nonzero polynomial-coefficient operator $M$ annihilating $\varphi$ on $\R\setminus\{0\}$. Viewed as a tempered distribution, $M\varphi$ is supported in $\{0\}$ and is therefore a finite linear combination of derivatives of the Dirac mass $\delta_0$. Multiplying $M$ on the left by $t^N$ for $N$ sufficiently large gives a nonzero operator $t^NM$ satisfying $t^NM\varphi=0$ in tempered distributions. Applying $\mathcal F^{-1}$ produces a nonzero polynomial-coefficient operator $L$ annihilating $f$ distributionally, and hence pointwise on $\R$ because $f$ is smooth. Taking the real or imaginary part of the coefficients of $L$ (whichever is nonzero) yields an operator with real polynomial coefficients.

\emph{Distribution function.} If a nonzero operator $L$ annihilates $f$, then $L\circ\frac{\mathrm d}{\mathrm dx}$ is a nonzero operator annihilating $G$. Conversely, suppose $G$ satisfies a nonzero polynomial-coefficient equation of order $d$. The case $d=0$ is impossible since $G$ is not identically zero. For $d\ge1$, away from the finite set of zeros of the leading coefficient, every higher derivative of $G$ lies in the $\R(x)$-span of $G,G',\dots,G^{(d-1)}$. Consequently, the $d+1$ derivatives $f,f',\dots,f^{(d)}$ of $f=G'$ are linearly dependent over $\R(x)$. Clearing denominators and invoking continuity of $f$ and its derivatives yields a nonzero polynomial-coefficient linear equation for $f$ on $\R$.
\end{proof}

\section{Algebraic differential equations}\label{sec:ade}

We prove Theorem~\ref{thm:ade} and Corollary~\ref{cor:weibull}. The main tool is a statement on formal power series: the exact growth order of a divergent solution of an algebraic differential equation is a rational number. For irrational $\alpha$, the expansions of the stable densities have growth order $\alpha-1$ or $\frac1\alpha-1$.

\subsection{Closure properties}\label{subsec:closure-da}

Let $J\subset\R$ be a nonempty open interval. An analytic function $u:J\to\C$ is \emph{differentially algebraic} on $J$ if there are $m\ge0$ and a nonzero polynomial $A$ with complex coefficients such that $A(x,u,u',\dots,u^{(m)})=0$ on $J$. For a real-valued $u$, one obtains the same functions with real coefficients, by taking the product of $A$ and its conjugate. A formal power series is called differentially algebraic if it satisfies such an equation in $\C[[x]]$.

\begin{lemma}[Closure properties]\label{lem:closure-da}
\begin{enumerate}
\item[\textup{(a)}] Sums, products, quotients, derivatives and antiderivatives of differentially algebraic functions on $J$ are differentially algebraic, whenever they are analytic on $J$.
\item[\textup{(b)}] Compositions of differentially algebraic functions, and inverses of differentially algebraic functions with nonvanishing derivative, are differentially algebraic.
\item[\textup{(c)}] If $u$ is analytic on a connected open set $\Omega\subset\C$ containing $J$ and is differentially algebraic on $J$, then for every $c\in\C\setminus\{0\}$ and every open interval $J'$ with $cJ'\subset\Omega$, the function $x\mapsto u(cx)$ is differentially algebraic on $J'$.
\end{enumerate}
\end{lemma}
\begin{proof}
The function $u$ is differentially algebraic if and only if the field generated by $x$ and by all the derivatives of $u$ has finite transcendence degree over $\C$. Indeed, differentiating an equation of minimal order and degree expresses all higher derivatives as rational functions of the lower ones. This criterion gives~(a). For~(b), the chain rule expresses the derivatives of $u_2\circ u_1$ and of $u^{-1}$ through finitely many algebraically independent functions; see~\cite{Rubel1989} for these classical facts. For~(c), the equation holds on $\Omega$ by the identity theorem, and one replaces $x$ by $cx$.
\end{proof}

Every function built in finitely many steps from $x$ and constants by algebraic operations, $\exp$, $\log$, trigonometric functions and their inverses, antiderivatives, solutions of linear differential equations with coefficients already obtained (for instance Bessel, Airy and generalized hypergeometric functions), compositions and local inverses is therefore differentially algebraic on every interval on which it is analytic. The Gamma function is not differentially algebraic, by a theorem of H\"older~\cite{Holder1887}, and is not covered.

\subsection{The growth order of a formal solution}\label{subsec:gevrey}

A formal power series $\widehat y=\sum_{n\ge0}a_nx^n\in\C[[x]]$ is \emph{Gevrey of order $\sigma\ge0$} if $|a_n|\le C^{n+1}(n!)^\sigma$ for some $C$ and all $n\ge0$. The series is Gevrey of order $0$ if and only if it has a positive radius of convergence. By a theorem of Maillet~\cite{Maillet1903}, a formal solution of an algebraic differential equation is Gevrey of some finite order.

Euler's series $E(x)=\sum_{n\ge0}(-1)^nn!\,x^n$ of Example~\ref{ex:euler} satisfies $x^2E'+(x+1)E=1$. Indeed, for $n\ge1$, the coefficient of $x^n$ on the left-hand side is $(-1)^{n-1}(n-1)!\,(n-1)+(-1)^{n-1}(n-1)!+(-1)^nn!=0$. This series is Gevrey of order $1$ and of no smaller order. The series $\sum_{n\ge0}\Gamma(1+n\sqrt2)\,x^n$ is Gevrey of order $\sqrt2$ and of no smaller order. By the next theorem, it satisfies no algebraic differential equation.

\begin{theorem}[Exact Gevrey order; Malgrange~\cite{Malgrange1989}, Sibuya~{\cite[Appendix~2]{Sibuya1990}}]\label{thm:gevrey}
Let $\widehat y\in\C[[x]]$ be a differentially algebraic formal power series, and let $\sigma_*$ be the infimum of the orders $\sigma\ge0$ for which $\widehat y$ is Gevrey of order $\sigma$. Then $\widehat y$ is Gevrey of order $\sigma_*$, and $\sigma_*$ is a rational number. In particular, if $\widehat y$ is Gevrey of order $\sigma$ for every $\sigma>0$, then it converges.
\end{theorem}

Malgrange bounds the order through the Newton polygon of the equation linearized at $\widehat y$, and Sibuya proves that the order is exactly $0$ or the reciprocal of one of the slopes of this polygon; see Gontsov and Goryuchkina~\cite{GontsovGoryuchkina2016} for the statements and their history. For linear equations, the result is due to Ramis~\cite{Ramis1978}. We include a short proof. It uses Maillet's theorem, which gives a finite Gevrey order, the recurrence for the coefficients, and two weighted norms. In our proof, a slope is defined as the reciprocal of a slope of the classical polygon, so that the order itself is a slope.

The idea is visible on Euler's series $E$. With $\delta=x\frac{\mathrm d}{\mathrm dx}$, the equation $x^2E'+(x+1)E=1$ becomes $x\,\delta E+(x+1)E=1$. The coefficient of $x^n$ gives $a_n+n\,a_{n-1}=0$ for $n\ge1$. The factor of $a_n$ has degree $d_0=0$ in $n$, and the factor of $a_{n-1}$ has degree $d_1=1$. The coefficients therefore grow like $(n!)^{(d_1-d_0)/1}$, and the order $1$ is a quotient of differences of integers. In general, the order is determined by two terms of the recurrence that balance each other. The proof shows that a series whose order is not such a quotient would also have a smaller order. The first norm describes the growth that is known, and the second norm the growth that we want to prove.

\begin{proof}
Let $\delta\defeq x\frac{\mathrm d}{\mathrm dx}$, so that $\delta x^n=nx^n$. Since $x^jy^{(j)}=\delta(\delta-1)\cdots(\delta-j+1)y$, there is a nonzero polynomial $P$ with $P(x,\widehat y,\delta\widehat y,\dots,\delta^m\widehat y)=0$. We choose $P$ of minimal order $m$ and then of minimal degree in the last variable, so that $\frac{\partial P}{\partial y_m}(x,\widehat y,\dots,\delta^m\widehat y)\ne0$.

\emph{Step 1: a Newton polygon.} Write
\[
\frac{\partial P}{\partial y_j}(x,\widehat y,\dots,\delta^m\widehat y)=\sum_{i\ge0}\gamma_{ij}x^i,\qquad q_i(n)\defeq\sum_{j=0}^m\gamma_{ij}n^j,\qquad d_i\defeq\deg q_i\in\{-\infty,0,\dots,m\}.
\]
By the choice of $P$, $d_i=m$ for at least one $i$. For $\sigma\ge0$, let $D(\sigma)\defeq\max_i(d_i-\sigma i)$. The maximum exists. We call $\sigma>0$ a \emph{slope} if it is attained for two different indices $i$. A slope is a quotient $(d_i-d_{i'})/(i-i')$, so it is rational. The function $D$ is convex and piecewise affine, and it is differentiable at every $\sigma>0$ that is not a slope. There are at most $m$ slopes, because the maximum is attained for finitely many indices $i$, and the values $d_i\in\{0,\dots,m\}$ of these indices increase with $i$.

Fix $\sigma'\ge0$, and let $I$ be the smallest index $i$ with $d_i-\sigma'i=D(\sigma')$. There are $\eta>0$ and $\epsilon_0>0$ such that, for all $\sigma\in[\sigma',\sigma'+\epsilon_0]$,
\begin{equation}\label{eq:vertex}
d_i-\sigma i\le d_I-\sigma I-\eta\quad(i<I),\qquad d_i-\sigma i\le d_I-\sigma I\quad(i>I).
\end{equation}
On a compact interval of values $\sigma'>0$ that contains no slope, the numbers $\eta$ and $\epsilon_0$ can be chosen independently of $\sigma'$. We prove the following claim.

\smallskip
\emph{Claim. There is $\epsilon\in\ocinterval{0}{\epsilon_0}$, depending only on $I$, $\eta$ and $\epsilon_0$, such that if $\widehat y$ is Gevrey of some order $\sigma_1<\sigma'+\epsilon$, then $\widehat y$ is Gevrey of order $\sigma'$.}

\smallskip
The claim implies the theorem, since $\sigma_*<\infty$ by Maillet's theorem. With $\sigma'=\sigma_*$, it shows that $\widehat y$ is Gevrey of order $\sigma_*$. Suppose that $\sigma_*>0$ is not a slope. For $\sigma'<\sigma_*$ close enough to $\sigma_*$, the claim applies with a uniform $\epsilon$, and gives a Gevrey order smaller than $\sigma_*$. This is a contradiction. Hence $\sigma_*$ is $0$ or a slope.

\emph{Step 2: the recurrence.} Let $\sigma''\defeq\sigma'+\epsilon$, with $\epsilon$ to be chosen, and let $\sigma$ be one of the numbers $\sigma'$ and $\sigma''$. We fix an integer $N$ with $N+1\ge2I+4$ and, if $\sigma'>0$, $N\ge I+m/\sigma'$. Let $w\defeq\sum_{n>N}a_nx^n$ and $\widehat y=y_N+w$. Taylor's formula gives
\[
0=P(x,y_N,\dots,\delta^my_N)+\sum_{j=0}^mc_j(x)\,\delta^jw+\sum_{|\boldsymbol\beta|\ge2}A_{\boldsymbol\beta}(x)\prod_{j=0}^m(\delta^jw)^{\beta_j},
\]
where the $c_j$ and the finitely many $A_{\boldsymbol\beta}$ are polynomials in $x$. The coefficients of $x^i$ in $c_j$ and in $\frac{\partial P}{\partial y_j}(x,\widehat y,\dots)$ agree for $i\le N$. Let $\widetilde q_i(n)\defeq\sum_j[x^i]c_j\,n^j$. Then $\widetilde q_i=q_i$ for $i\le N$, $\widetilde q_i$ has degree at most $m$ for all $i$, and $\widetilde q_i=0$ for large $i$. For all large $n$, the coefficient of $x^{n+I}$ gives
\begin{equation}\label{eq:rec}
a_n=-\frac1{q_I(n)}\Big[\sum_{i\ne I}\widetilde q_i(n+I-i)\,a_{n+I-i}+\sum_{|\boldsymbol\beta|\ge2}[x^{n+I}]\,A_{\boldsymbol\beta}\prod_{j=0}^m(\delta^jw)^{\beta_j}\Big].
\end{equation}
Let $\Lambda\ge1$, $q\defeq\max(1,(I+1)/\eta)$ and $n_0\defeq\lceil\Lambda^q\rceil$. For sequences $b=(b_n)_{n>N}$, let
\[
\|b\|_\sigma\defeq\sup_{n>N}\frac{|b_n|}{\omega_n^{(\sigma)}},\qquad \omega_n^{(\sigma)}\defeq\Lambda^n\,(n!)^\sigma\,n^{-(m+2)} .
\]
Let $T(b)_n\defeq a_n$ for $N<n<n_0$, and for $n\ge n_0$ let $T(b)_n$ be the right-hand side of~\eqref{eq:rec} with $a$ replaced by $b$. By~\eqref{eq:rec}, $a=(a_n)_{n>N}$ is a fixed point of $T$ when $\Lambda$ is large. The terms with $i<I$ in~\eqref{eq:rec} contain coefficients whose index is larger than $n$. The formula is therefore not a recurrence in the usual sense, and we use a fixed-point argument. In Steps~3 and~4, $C$ denotes constants that do not depend on $\Lambda$ and $n$.

\emph{Step 3: $T$ is a contraction.} Let $n\ge n_0$. In the linear terms of~\eqref{eq:rec}, $n+I-i$ is between $n/2$ and $2n$ for large $\Lambda$, because $i$ is bounded. Since $|q_I(n)|\ge n^{d_I}/C$, the term of index $i$ is at most
\[
C\|b\|_\sigma\,\omega_n^{(\sigma)}\,\Lambda^{I-i}\,n^{(d_i-\sigma i)-(d_I-\sigma I)}\qquad\text{for }i\le N,
\]
and for $i>N$ the same holds with $d_i$ replaced by $m$. For $i<I$, \eqref{eq:vertex} and $n\ge\Lambda^q$ bound the factor by $\Lambda^{I}n^{-\eta}\le\Lambda^{-1}$. For $I<i\le N$, it is at most $\Lambda^{-1}$ by~\eqref{eq:vertex}. For $i>N$, it is at most $\Lambda^{-1}$ as well: if $\sigma'>0$, then $m-\sigma i\le-\sigma I\le d_I-\sigma I$ by the choice of $N$, and if $\sigma'=0$, then $d_I=m$.

Consider a nonlinear term of degree $\ell=|\boldsymbol\beta|\ge2$. It is a sum over $k_1,\dots,k_\ell>N$ with $k_1+\dots+k_\ell=n+I-i$, $i\ge0$, of products of factors $k_\iota^{j_\iota}b_{k_\iota}$ with $j_\iota\le m$. Each factor is at most $\|b\|_\sigma\Lambda^{k_\iota}(k_\iota!)^\sigma k_\iota^{-2}$. Moving units from the smaller to the larger indices increases the product of the factorials, so $\prod_\iota k_\iota!\le C\,(n+I-N-1)!$. The sum of $\prod_\iota k_\iota^{-2}$ over all the decompositions of a number $k\ge n/2$ is at most $Cn^{-2}$. The term is therefore at most
\[
C\|b\|_\sigma^\ell\,\Lambda^{n+I}\,\big((n+I-N-1)!\big)^\sigma n^{-2}\,n^{-d_I}
\le C\|b\|_\sigma^\ell\,\Lambda^{I}\,\omega_n^{(\sigma)}\,n^{m-d_I-\sigma(N+1-I)} .
\]
The exponent of $n$ is at most $0$: if $\sigma'>0$, by the choice of $N$, and if $\sigma'=0$, because $d_I=m$. The same estimate for differences shows that on the ball $\|b\|_\sigma\le\rho\defeq\Lambda^{-I-1}$ the map $T$ has a Lipschitz constant at most $C\Lambda^{-1}+C\rho\Lambda^{I}\le C\Lambda^{-1}$, which is smaller than $\frac12$ for large $\Lambda$.

\emph{Step 4: the given coefficients.} Set $\epsilon\defeq\min(\epsilon_0,\frac1{4q})$, and suppose that $|a_n|\le C^{n}(n!)^{\sigma_1}$ for $n>N$, with $\sigma_1<\sigma''$. If $\sigma_1\le\sigma'$, there is nothing to prove, so let $\sigma_1>\sigma'$. For $N<n<n_0$ we have $n^{\sigma_1-\sigma'}\le\Lambda^{q\epsilon}\le\Lambda^{1/4}$, so
\[
\frac{|a_n|}{\omega_n^{(\sigma')}}\le n^{m+2}\Big(\frac{Cn^{\sigma_1-\sigma'}}\Lambda\Big)^n\le n^{m+2}\big(C\Lambda^{-3/4}\big)^n\le C\Lambda^{-(N+1)/2}\le\tfrac12\rho
\]
for large $\Lambda$, since $\frac{N+1}2\ge I+2$. As $\omega^{(\sigma')}_n\le\omega^{(\sigma'')}_n$, the same bound holds with $\sigma''$ for these $n$. For $n\ge n_0$, $(n!)^{\sigma_1-\sigma''}C^n$ is bounded, and $|a_n|/\omega_n^{(\sigma'')}\le Cn^{m+2}\Lambda^{-n}\le\rho$. Hence $\|a\|_{\sigma''}\le\rho$.

For $n\ge n_0$, we have $T(0)_n=0$, because the bracket in~\eqref{eq:rec} vanishes for the zero sequence. The bound for $N<n<n_0$ thus gives $\|T(0)\|\le\frac12\rho$ in both norms. Since the Lipschitz constant of $T$ is at most $\frac12$, it follows that $T$ maps the ball of radius $\rho$ into itself and is a contraction there, both for $\|\cdot\|_{\sigma'}$ and for $\|\cdot\|_{\sigma''}$. The fixed point in the ball of $\|\cdot\|_{\sigma'}$ belongs to the ball of $\|\cdot\|_{\sigma''}$, where $a$ is the unique fixed point. The two sequences are equal, and $\|a\|_{\sigma'}\le\rho$. This proves the claim.
\end{proof}

We use the theorem in the following form.

\begin{corollary}[Criterion]\label{cor:criterion}
Let $\sigma\ge0$. Let $u:\oointerval{0}{\varepsilon}\to\C$ be differentially algebraic on $\oointerval{0}{\varepsilon}$, and suppose that $u$ and all its derivatives have limits at $0^+$, or, more generally, that $u$ and its derivatives have the asymptotic expansions at $0^+$ obtained by termwise differentiation of a formal power series $\widehat u=\sum_{n\ge0}a_nx^n$. If $|a_n|\le C^{n+1}(n!)^\sigma$ for all $n$ and $|a_n|\ge C^{-n-1}(n!)^\sigma$ for infinitely many $n$, then $\sigma$ is rational. If $|a_n|\le C_\sigma^{n+1}(n!)^\sigma$ for every $\sigma>0$, then $\widehat u$ converges.
\end{corollary}
\begin{proof}
Asymptotic expansions can be added and multiplied, and they are unique. Hence $\widehat u$ satisfies the same algebraic differential equation as $u$, and Theorem~\ref{thm:gevrey} applies. In the first case, the exact order is $\sigma$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:ade}}\label{subsec:proof-ade}

\begin{proof}[Proof of Theorem~\ref{thm:ade}]
\emph{Sufficiency} follows from Theorem~\ref{thm:dfinite} for the density and the distribution function, and from Lemma~\ref{lem:closure-da}(b) for the quantile function, whose derivative does not vanish.

\emph{Necessity: reductions.} By Lemma~\ref{lem:closure-da}, if the distribution function or the quantile function is differentially algebraic on an open interval, then the density $f$ is differentially algebraic on an open interval $J$ on which it is positive. We may assume the normalization~\eqref{eq:cf} and, after reflection, the following. If $\alpha\ge1$, then $f$ is analytic on $\R$, the equation holds on $\R$ by the identity theorem, and we assume $\beta\ge0$. If $\alpha<1$, we assume $J\subset\oointerval{0}{\infty}$, so $\beta>-1$ because $f>0$ on $J$. Then the equation holds on $\oointerval{0}{\infty}$. We suppose that $\alpha$ is irrational, or that $\alpha=1$ and $\beta\ne0$, and we derive a contradiction in each of the four regimes.

\emph{Case 1: $1<\alpha<2$, $\alpha$ irrational.} The function $u(z)\defeq xf(x)$, $x=z^{-1/\alpha}$, is differentially algebraic on $\oointerval{0}{\infty}$. By Lemma~\ref{lem:exp}(a), it has the expansion $\sum_{n\ge1}a_nz^n$ at $0^+$. Applied to the two conjugate halves of the Fourier integral, the proof of that lemma gives the expansion uniformly for complex $x$ with $|\arg x|\le\frac\delta2$, because $\Ree(ixe^{-i\delta})\ge|x|\sin\frac\delta2$ there. By Cauchy's estimates, the expansion can be differentiated term by term. We have $|a_n|\le C^{n+1}(n!)^{\alpha-1}$, and the proof of Proposition~\ref{prop:twosided} gives $|\sin(n\omega)|\ge\frac12\sin\omega>0$ for infinitely many $n$. For these $n$, $|a_n|\ge C^{-n-1}(n!)^{\alpha-1}$. Corollary~\ref{cor:criterion} shows that $\alpha-1$ is rational, a contradiction.

\emph{Case 2: $0<\alpha<1$, $\alpha$ irrational, $|\beta|<1$.} The function $f$ is infinitely differentiable on $\R$, since $|\varphi(t)|=e^{-|t|^\alpha}$, and its Taylor coefficients at $0$ are the $b_n$ of Lemma~\ref{lem:exp}(b), a formula that holds for $-1<\beta<1$. Since $|\theta|<\frac{\pi\alpha}2$, we have $0<\chi<\pi$, and $|\sin((n+1)\chi)|\ge\frac12\sin\chi$ for infinitely many $n$. By Stirling's formula, the exact order of $\sum b_nx^n$ is $\frac1\alpha-1$, which is irrational. This contradicts Corollary~\ref{cor:criterion}.

\emph{Case 3: $0<\alpha<1$, $\alpha$ irrational, $\beta=1$.} All the coefficients $b_n$ vanish, so the expansion of $f$ at $0$ gives no information. The rotated functions $z\mapsto H(cz)$ below satisfy algebraic differential equations as well. We choose a sum of them that telescopes and whose expansion is divergent and different from zero. After a change of scale, \eqref{eq:laplace} holds and $\nu=1$. By Lemma~\ref{lem:exp}(a), $xf(x)=H(x^{-\alpha})$ for $x>0$ with the entire function
\[
H(z)\defeq\frac1\pi\sum_{n\ge1}(-1)^{n-1}\frac{\Gamma(\alpha n+1)}{n!}\sin(n\pi\alpha)\,z^n .
\]
By Lemma~\ref{lem:closure-da}, $H$ is differentially algebraic on $\oointerval{0}{\infty}$, and so is $z\mapsto H(cz)$ for every $c\in\C\setminus\{0\}$. Let
\begin{equation}\label{eq:Kdef}
K(z)\defeq\int_0^\infty e^{-u-zu^\alpha}\dd u=\sum_{n\ge0}\frac{(-1)^n\Gamma(\alpha n+1)}{n!}\,z^n ,
\end{equation}
which is also entire. Comparing coefficients, we have $H(z)=-\frac1{2\pi i}\big(K(e^{i\pi\alpha}z)-K(e^{-i\pi\alpha}z)\big)$. A telescoping sum gives, for every integer $k\ge1$,
\begin{equation}\label{eq:telescope}
D_k(z)\defeq K(e^{2\pi ik\alpha}z)-K(z)=-2\pi i\sum_{j=0}^{k-1}H\big(e^{i\pi(2j+1)\alpha}z\big).
\end{equation}
Hence $D_k$ is differentially algebraic on $\oointerval{0}{\infty}$.

We need the behavior of $K$ at infinity. Let $|\arg z|<\frac\pi2(1+\alpha)$. There is an angle $\psi$ with $|\psi|<\frac\pi2$ and $|\arg z+\alpha\psi|<\frac\pi2$, and the integral~\eqref{eq:Kdef} can be taken along $\arg u=\psi$. Since $|e^{-u}-\sum_{n<N}\frac{(-u)^n}{n!}|\le\frac{|u|^N}{N!}$ for $\Ree u\ge0$, integration of the terms $u^ne^{-zu^\alpha}$ gives
\begin{equation}\label{eq:Kasym}
K(z)=\sum_{n<N}e_n\,z^{-(n+1)/\alpha}+O\big(|z|^{-(N+1)/\alpha}\big),\qquad e_n\defeq\frac{(-1)^n}{\alpha\,n!}\,\Gamma\Big(\frac{n+1}\alpha\Big),
\end{equation}
with the branch $\arg z\in\oointerval{-\pi}{\pi}$, uniformly in every smaller closed sector. The expansion can be differentiated term by term.

Let $k$ be the integer nearest to $\frac1\alpha$, so that $k\ge1$ and $|k\alpha-1|\le\frac\alpha2$. The number $e^{2\pi ik\alpha}$ has the argument $2\pi(k\alpha-1)$, whose modulus is at most $\pi\alpha<\frac\pi2(1+\alpha)$. For $z>0$, we may therefore apply~\eqref{eq:Kasym} at both points of~\eqref{eq:telescope}. Since $e^{-2\pi i(k\alpha-1)(n+1)/\alpha}=e^{2\pi i(n+1)/\alpha}$, we obtain with $x=z^{-1/\alpha}$
\[
D_k(x^{-\alpha})\sim\sum_{n\ge0}e_n\big(e^{2\pi i(n+1)/\alpha}-1\big)\,x^{n+1}\qquad(x\to0^+),
\]
together with all derivatives. The left-hand side is differentially algebraic in $x$. Since $\frac1\alpha$ is irrational, $|e^{2\pi i(n+1)/\alpha}-1|=2|\sin(\pi(n+1)/\alpha)|$ is at least $|\sin(\pi/\alpha)|>0$ for infinitely many $n$, by the sine inequality of Proposition~\ref{prop:twosided}. The exact order of the series is again $\frac1\alpha-1$, and Corollary~\ref{cor:criterion} gives a contradiction.

\emph{Case 4: $\alpha=1$, $0<\beta\le1$.} The function $u(\eta)\defeq x\tilde f(x)$, where $\tilde f(x)=f(x+\kappa\log x)$ and $x=1/\eta$, is differentially algebraic on $\oointerval{0}{1}$. In Section~\ref{sec:one} we obtained
\[
u(\eta)=\frac1\pi\Imm\int_0^\infty e^{-\xi}e^{\eta\xi(i(1+\beta)-\kappa\log\xi)}\dd\xi ,
\]
and the bounds given there on the derivatives with respect to $\eta$ show that $u$ is infinitely differentiable on $[0,1]$, with Taylor coefficients $c_n$ at $0$ given by~\eqref{eq:cn}. Let $0<\varsigma<1$. Since $1+\beta+\kappa|\log\xi|\le C(\xi^\varsigma+\xi^{-\varsigma})$ for $\xi>0$,
\[
|c_n|\le\frac{(2C)^n}{\pi\,n!}\int_0^\infty e^{-\xi}\big(\xi^{n(1+\varsigma)}+\xi^{n(1-\varsigma)}\big)\dd\xi\le\frac{(2C)^n}{\pi\,n!}\big(\Gamma(n(1+\varsigma)+1)+\Gamma(n(1-\varsigma)+1)\big).
\]
Hence $\sum c_n\eta^n$ is Gevrey of order $\varsigma$ for every $\varsigma>0$. By Corollary~\ref{cor:criterion}, it converges, so $(c_n)$ grows at most geometrically. Steps~3 and~4 of the proof of Proposition~\ref{prop:one} show that this is impossible: they use only the bound $|c_n|\le C^n$.
\end{proof}

\subsection{Laplace transforms}\label{subsec:laplace-ade}

\begin{proof}[Proof of Corollary~\ref{cor:weibull}]
Let $\mathcal L(s)\defeq\EE[e^{-sX}]$. This function is analytic on $\{\Ree s>0\}$, so an algebraic differential equation on an open interval of $\oointerval{0}{\infty}$ holds on $\oointerval{0}{\infty}$. All the moments are finite, so $\mathcal L^{(n)}(s)\to(-1)^n\EE[X^n]$ as $s\to0^+$. By Taylor's formula, $\mathcal L$ has at $0^+$ the expansion with coefficients $(-1)^n\EE[X^n]/n!$, which is differentially algebraic. Maillet's theorem and Corollary~\ref{cor:criterion} give~(i).

(ii) In the lognormal case, $\EE[X^n]=e^{n\mu+n^2\varsigma^2/2}$ with $\varsigma>0$, which exceeds $C^n(n!)^{\sigma+1}$ for large $n$, for all $C$ and $\sigma$. This contradicts~(i).

(iii) In the Weibull case, $\EE[X^n]=\Gamma(1+\frac n\tau)$ after a change of scale, and the exact order of $\sum\EE[X^n]s^n/n!$ is $\frac1\tau-1$. If $\mathcal L$ is differentially algebraic, then $\tau$ is rational. Conversely, let $\tau=\frac pq$ with positive integers $p<q$. The substitution $x=u^q$ gives $\mathcal L(s)=p\,I_{p-1}(s)$ with $I_k(s)\defeq\int_0^\infty u^ke^{-su^q-u^p}\dd u$. We have $I_k'=-I_{k+q}$, and integration by parts gives $(k+1)I_k=qsI_{k+q}+pI_{k+p}$ for $k\ge0$. Hence every $I_k$ is a combination of $I_0,\dots,I_{q-1}$ with coefficients in $\R(s)$, and the space spanned by these functions over $\R(s)$ is closed under differentiation. The functions $\mathcal L,\mathcal L',\dots,\mathcal L^{(q)}$ are therefore linearly dependent over $\R(s)$.
\end{proof}

\section{Larger classes of functions}\label{sec:larger}

\subsection{Convergent generalized power series}

Definition~\ref{def:closed} is built on convergent power series with integer exponents, but one can equally permit real exponents. A \emph{generalized power series} is a formal sum $\sum_{r\in J}a_rx^r$, where $J\subset\cointerval{0}{\infty}$ is a well-ordered set (every nonempty subset of $J$ has a least element). It is \emph{convergent} if $\sum_{r\in J}|a_r|\rho^r<\infty$ for some $\rho>0$, in which case it defines a function on $[0,\rho]$; the multivariable notion is analogous. Let $\Rans$ denote the structure generated by $\exp$ and all functions given by convergent generalized power series. By van den Dries and Speissegger~\cite{DriesSpeissegger1998,DriesSpeissegger2000}, $\Rans$ is o-minimal and contains $\Ran$.

This class is strictly larger than $\cD$. For example, it contains the Riemann zeta function on $\oointerval{2}{\infty}$, since $\zeta(s)=\sum_{n\ge1}n^{-s}=\sum_{n\ge1}x^{\log n}$ with $x=e^{-s}$. By contrast, $\zeta\notin\cD$ on $\oointerval{2}{\infty}$: because $(s-1)\zeta(s)$ is analytic near $[1,2]$, $\zeta$ belongs to $\cD$ on $\ocinterval{1}{2}$, so definability on $\oointerval{2}{\infty}$ would force $\zeta$ to belong to $\cD$ on $\oointerval{1}{\infty}$, which is ruled out by~\cite[Corollary~5.14]{DMM1997}.

\begin{proposition}\label{prop:larger}
Theorems~\ref{thm:A} and~\ref{thm:B} and Corollaries~\ref{cor:cdf} and~\ref{cor:LN} remain valid when $\cD$ is replaced by the class of one-variable functions, on an interval, that are definable in $\Rans$.
\end{proposition}

Our previous proofs rely on only two features of $\cD$: closure under the operations of Section~\ref{subsec:closed} (which holds in any structure) and Lemma~\ref{lem:DMM}. It therefore suffices to extend Lemma~\ref{lem:DMM} to functions $F$ definable in $\Rans$, which we deduce from a theorem of Rolin, Servi, and Speissegger~\cite{RSS2024} after briefly recalling the terminology.

\emph{Germs.} Two functions defined for all sufficiently large $y$ determine the same \emph{germ} at $\infty$ if they coincide for all sufficiently large $y$. Let $\mathcal K\defeq\{\text{germs at }\infty\text{ of functions definable in }\Rans\}$. By o-minimality, every definable function is identically zero, strictly positive, or strictly negative for all large $y$, making $\mathcal K$ an ordered field.

\emph{Transseries.} A transseries in $Y$ is a formal sum $\sum_{\lambda<\lambda_0}e_\lambda\fm_\lambda$ with nonzero real coefficients $e_\lambda$ and \emph{monomials} $\fm_\lambda$, which are formal products of real powers of $Y$, exponentials, and iterated logarithms, listed in strictly decreasing order of asymptotic size, such as $Y^2+3Y^{-1}-Y^{-2}\log Y+e^{-Y}$. The indices $\lambda$ are ordinals, since infinitely many terms may precede a given one (for instance, all powers $Y^{-n}$ precede $e^{-Y}$). A \emph{truncation} of a transseries is the partial sum of all terms before a given ordinal index.

\begin{proof}[Proof of Proposition~\ref{prop:larger}]
Let $F$ be definable in $\Rans$ with $F(y)\sim\sum_{n\ge0}a_ny^{-n}$ as $y\to\infty$. If only finitely many $a_n$ are nonzero, there is nothing to prove. Otherwise, enumerate the nonzero indices as $n_0<n_1<\cdots$ and set $F_k(y)\defeq\sum_{j<k}a_{n_j}y^{-n_j}$, so that $F(y)-F_k(y)\sim a_{n_k}y^{-n_k}$ as $y\to\infty$.

By the main theorem of~\cite[Section~4]{RSS2024}, there exists an order-preserving field embedding $\iota$ from $\mathcal K$ into the field of transseries such that $\iota(y)=Y$ and such that every truncation of an element of $\iota(\mathcal K)$ again lies in $\iota(\mathcal K)$. Write $\iota(F)=\sum_{\lambda<\lambda_0}e_\lambda\fm_\lambda$, and let $F_{(\lambda)}\in\mathcal K$ be the germ whose image is the truncation $\sum_{\lambda'<\lambda}e_{\lambda'}\fm_{\lambda'}$; then $F-F_{(\lambda)}\sim e_\lambda\,\iota^{-1}(\fm_\lambda)$ at $\infty$.

We prove by induction on $k\ge0$ that $\fm_k=Y^{-n_k}$ and $e_k=a_{n_k}$. Assuming this holds for all indices smaller than $k$, we have $F_{(k)}=F_k\ne F$, so $\lambda_0>k$ and $e_k\,\iota^{-1}(\fm_k)\sim a_{n_k}y^{-n_k}$. Since two monomials whose ratio has a finite nonzero limit must coincide, the induction step follows.

Consequently, the truncation of $\iota(F)$ at the first infinite ordinal is $\sum_{n\ge0}a_nY^{-n}$, which belongs to $\iota(\mathcal K)$. By~\cite[Lemma~5.2(2)]{RSS2024}, every series in nonnegative powers of $Y^{-1}$ belonging to $\iota(\mathcal K)$ is convergent, so $(a_n)$ grows at most geometrically.
\end{proof}

\subsection{Structures containing the Gamma function}

Still larger o-minimal structures exist. Van den Dries and Speissegger~\cite{DriesSpeissegger2000} constructed an o-minimal structure in which $\exp$, all restricted analytic functions, and the Gamma function $\Gamma$ on $\oointerval{0}{\infty}$ are definable. In such a structure Lemma~\ref{lem:DMM} fails: by~\eqref{eq:loggamma}, the definable function $\log\Gamma(1+z)-(z+\frac12)\log z+z-\frac12\log(2\pi)$ admits the divergent asymptotic expansion $\St(z)$, reflecting the fact that this structure incorporates multisummable divergent series.

Adjoining $\sin$ on $\R$ destroys o-minimality and makes all Borel functions definable; adjoining $\Gamma$ admits functions defined by divergent series. The class $\cD$ and its extension $\Rans$ in Proposition~\ref{prop:larger} consist of functions constructed in finitely many steps from convergent series, $\exp$, and $\log$. Among all stable densities, only the Gaussian, Cauchy, and L\'evy densities belong to them.

\section*{Declarations}

\paragraph{Code and data availability.}
No data were used, and the proofs do not depend on any computation. The manuscript source and the program \texttt{make\_figure.py} (in the folder \texttt{verification}), which computes the curves of Figure~\ref{fig:domain}, are available at \url{https://github.com/AdrienPortier/stable-densities-definability}.

\paragraph{Funding.}
This work received no external funding.

\paragraph{Use of AI tools.}
AI tools, mainly Claude Opus~5.6 (Anthropic), assisted in the preparation of this work, including the proofs, the programs and the text. The author assumes responsibility for all content.

\end{document}